\documentclass[12pt,oneside]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[paperwidth=7.75in,paperheight=10.25in,left=1.07in,right=1.07in,top=1.1in,bottom=1.08in,headheight=16pt]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{RGB}{22,52,69}
\definecolor{accent}{RGB}{11,92,94}
\usepackage[pdfencoding=auto,colorlinks,linkcolor=accent,urlcolor=accent,citecolor=accent]{hyperref}
\hypersetup{pdftitle={Electrovacuum realization and the critical dimension for charged initial data},pdfauthor={David Ganz}}
\pdftrailerid{}
\allowdisplaybreaks[2]
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\parthead}[1]{\par\medskip\noindent{\bfseries\color{accent}#1}\enspace}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Electrovacuum realization and the\\[3pt] critical dimension for charged\\[3pt] initial data\par}
\medskip
{\large David Ganz\par}
\end{center}
\begin{abstract}
Fix a scalar-flat asymptotically flat manifold with several ends. Among time-symmetric data in its normalized conformal class we prescribe all end masses and electric charges. In spatial dimension at least four, every vector realized under the charged scalar curvature inequality with zero total charge is also realized by smooth electrovacuum data. In dimension three a strict mass gap can occur, even if the source-free competitor is allowed scalar curvature surplus.

For interior end data in dimensions at least four, we can assign arbitrary signed totals of charge to finitely many disjoint open sets, subject only to conservation. For boundary data we give an exact criterion using harmonic measures. The construction combines transport on many transverse scales with a finite-dimensional correction of the masses.

We solve a nonlinear elliptic system for supporting functionals, determine attainment of the weighted mass infimum, and classify the neutral rays admitting minimizers at unbounded charge. For $\ell$ ends there are exactly $2^\ell-2$ such oriented rays.
\end{abstract}
\clearpage\tableofcontents
\section{The realization problem}

One can read mass and electric charge at each infinity of an initial data set. Which simultaneous readings require the presence of charged matter? We ask this question after fixing a conformal class and the length normalization at every end. The scalar curvature inequality includes a pointwise cost for charge density. Even so, in sufficiently high dimension all information about the necessity of a source disappears from the end readings as soon as their total charge vanishes.

Let $g_0$ be a complete scalar-flat metric on a connected smooth manifold without boundary, of dimension $n\ge3$ and with $l\ge2$ asymptotically flat ends. Section 2 specifies the decay. We use $l$ for the number denoted by $\ell$ in the abstract. A competitor consists of
\[
 g=W^{4/(n-2)}g_0,\qquad W\longrightarrow1,\qquad E\in\Gamma(TM)
\]
with $W>0$ and
\[
 R_g\ \ge\ (n-1)(n-2)|E|_g^2+2(n-1)|\operatorname{div}_g E|.
\]
All competitors are smooth. Call this the sourced class, which includes the case of zero divergence. The electrovacuum class requires equality and $\operatorname{div}_g E=0$. Both are time-symmetric constraints with zero magnetic field. Curl is free. In particular there is no imposed static lapse equation. We always compare within the same manifold with the same labeled ends.

Use the outward normal toward each infinity. Write $Q_i$ for the normalized electric flux there and $a_i$ for the increase of its ADM mass over that of $g_0$. Call a charge vector neutral if $\sum Q_i=0$. Let $\mathcal R$ denote the set of realized pairs $(a,Q)$, and $\mathcal R_Q$ its mass section. Use $\mathcal E_Q$ for the corresponding electrovacuum section. All these are actual images of smooth data. Closure will be indicated explicitly.

\subsection{Main theorems}

\parthead{Theorem A (critical dimension).}
For every reference as above in dimension $n\ge4$ and every neutral $Q$,
\[
                         \mathcal R_Q=\mathcal E_Q.
\]
In dimension three, whenever there are at least three ends, for any distinct $i,j$ there is a finite positive $T$ such that for $Q=t(e_i-e_j)$, $t>T$, one has
\[
  \inf_{a\in\mathcal R_Q}\sum_k a_k
  \ <\ \inf_{a\in\mathcal E_Q}\sum_k a_k .
\]
Here $e_i$ denotes the $i$th coordinate vector. The strict inequality survives enlargement of the right-hand class by arbitrary nonnegative scalar curvature surplus, and even by allowing charge densities supported in any one fixed compact set.

\smallskip
The threshold has another interpretation independent of dimension. Below and at $T$ a unique electrovacuum minimizes the sum of masses over the full class. Above $T$ the infimum has slope two and is never attained in that class. Thus in dimension at least four an infimum can fail to be attained even though every attained vector at the same charge has an electrovacuum representative. These statements follow from Theorems 7.1, 7.3 and 9.1.

\parthead{Theorem B (localization).}
Let $n\ge4$ and $(a,Q)\in\operatorname{int}\mathcal R$. In any prescribed finite family of disjoint nonempty open sets one may place arbitrary signed amounts of charge summing to $\sum_iQ_i$, of constant sign on each set, with compact support there and no other charge. All masses and end charges can be kept exactly fixed and equality in the scalar curvature inequality imposed throughout. For boundary data the exact criterion is given by Theorem 10.1.

\smallskip
Here the individual open sets are allowed to lie very far from the ends. There is no uniform bound on the conformal factors of the resulting solutions. In fact the argument makes a large conformal factor on a thin region an essential part of the construction. Holding fixed the geometry or the field on the complement of these open sets is a different problem.

\parthead{Theorem C (optimization).}
In every $n\ge3$ and for every positive weight vector $w$, the infimum at fixed charges is given by the smooth response to a supporting price, together with a weighted absolute value cost for residual charge. The response end data and residual are unique. Attainment occurs exactly for zero residual or residual strictly of one sign in every coordinate. For equal weights, among neutral directions exactly $2^l-2$ oriented rays have attainment at arbitrarily large strengths. They are indexed by ordered nontrivial cuts of the set of ends.

\smallskip
The precise formulas appear in Theorems 7.2 and 8.1. Even at large charge there is a detectable effect of the scalar-flat background. The constant term in the high-charge expansion recovers the entire matrix of mutual end conductances. Section 11 gives the reconstruction and some consequences, including an explicit two-ended formula.

\subsection{Previous work and the choice of constraints}

We use the normalization of ADM mass standard in geometric analysis. The asymptotic definition goes back to Arnowitt, Deser and Misner~\cite{ADM}. Bartnik~\cite{Bartnik} gives the analytic setting for asymptotically flat mass. Lee and Parker~\cite{LP} describe the conformal transformation law central to the scalar-flat constructions. Our weighted estimates are elementary versions of the elliptic theory on Euclidean ends developed, for instance, by McOwen~\cite{McOwen} and Bartnik. We include the estimates used for the nonlinear problem, since the improved end expansion is needed even at a degenerating price.

Mantegazza and Oronzio~\cite{MO} introduced an $X$-mass in which flux information accompanies the metric. McCormick~\cite{McC} used a scalar-flat representative to isolate a nonnegative remainder and obtained, in particular, a charged positive mass statement. We use the pointwise condition of his Theorem B, dividing both unnormalized flux quantities there by $2(n-1)|\mathbb S^{n-1}|$. In our problem the scalar-flat representative is prescribed. We optimize all ends together with separate positive weights, and study the full vector of readings. The comparison is relative to the background masses. No assumption about their signs enters the proof.

The harmonic pairs of Section 2 specialize on punctured Euclidean space to the geometrostatic solutions of Brill and Lindquist~\cite{BL}. The small mass geometry of these solutions is studied in~\cite{SA}. Fraser and Funkhouser~\cite{FF} consider an energy extremum problem for charged holes in a family with separation parameters. Here arbitrary changes of the electric one-form are permitted subject to the constraints. They already matter for arbitrarily small prescribed charges. When three distinct potential levels are present, a variation with curl supported in an arbitrarily prescribed open set decreases total mass.

Horizon inequalities concern different boundary conditions. The examples of Weinstein and Yamada~\cite{WY}, the work of Khuri, Weinstein and Yamada~\cite{KWY}, and the analysis of charged matter by McCormick~\cite{Matter} illustrate the roles of connectedness and charge density in that setting. The charged extensions in~\cite{ACP} and the one-ended area problem in~\cite{Ganz} also prescribe data absent here. We impose no enclosing area and allow no inner boundary. Replacing a designated end by a minimal surface and retaining only its flux would discard variables in our optimization.

There is a substantial literature on producing initial data by gluing, including the local constructions of Chru\'sciel, Isenberg and Pollack~\cite{CIP} and the non-vacuum constructions of Isenberg, Maxwell and Pollack~\cite{IMP}. We keep the reference manifold and conformal class fixed. The tube below carries a correcting vector field within that manifold. An elliptic equation then corrects the metric globally. The last step uses rapidly oscillating solenoidal fields. The elementary fact behind this step, that a divergence constraint permits plane waves transverse to their frequency, also occurs in work on relaxation under differential constraints~\cite{FM}. We need an approximation of the squared norm in $L^1$ uniform in a family of parameters, and give its construction directly.

\subsection{Why a dimension enters}

There are two distinct compactness questions. At a supporting price the solution satisfies auxiliary equations as well as the constraints. We exploit these equations to control fluxes in every dimension. An arbitrary minimizing sequence need satisfy only the constraints. Its locally convergent quantities are logarithmic derivatives and normalized electric one-forms. The conserved flux contains an additional factor $W^2$. Concentration of this factor is the central issue.

In three dimensions a transverse sphere is two-dimensional. Exponential integrability on that sphere, in the form of the Moser--Trudinger or Onofri inequality~\cite{Moser,Onofri}, permits the limiting flux to be computed from the logarithmic derivatives. In higher dimensions we construct a sequence whose flux cannot be read from these local limits.

To see the scaling, let $r$ denote transverse distance from an arc. A current on scale $r$ of unit longitudinal flux has size of order $r^{1-n}$. A Newton potential supported near the arc can be of order $\varepsilon r^{3-n}$ at small total source cost. The scalar constraint weights the squared current by the inverse cube of the conformal factor. Per unit of arc length the resulting upper bound has scale
\[
  r^{n-1}r^{2(1-n)}(\varepsilon r^{3-n})^{-3}
       =\varepsilon^{-3}r^{2n-8}.
\]
In dimension four a single scale gives no decay. Distributing the current over $N$ scales makes the contribution of each shell quadratic in $1/N$, while their number is linear. The charge densities at the endpoints must have exactly the same transverse marginals for this construction. Section 9 gives the estimates including the endpoint correction.

\subsection{Organization of the proof}

Sections 2 and 3 treat exact one-forms. Section 4 develops the unrestricted elliptic system and proves duality for strict prices. Section 5 uses independent variations of the two signed source densities to classify all realized boundary points, even when some supporting mass weights vanish. Section 6 controls limiting prices by a local iteration with weights that can grow without a uniform upper bound. Section 7 extracts the finite critical charge and the strict gap. Section 8 gives the large-charge classification.

For the realization theorems one can proceed from Section 7 directly to Sections 9 and 10. The essential inputs are the response at each positive weight, its continuity on faces, and the classification of realized boundary points. Approximation of a scalar infimum alone would leave two issues. One must approximate a vector lying strictly below the target in every component, and then hit the target by exact, simultaneous corrections. A logarithmic barrier handles the first issue and a degree argument on a ball handles the second.

\section{Harmonic pairs and variations with curl}

\subsection{Conventions}

Let $(M,g_0)$ be smooth, complete, connected, scalar flat, of dimension $n\ge3$, without boundary, with $l\ge2$ asymptotically flat ends and no other ends. Write $p=n-2$, $N=n-1$, $\omega=|\mathbb S^{n-1}|$. Assume $g_0-\delta=O_{2,\gamma}(r^{-\tau})$ for $\tau>p/2$ and $0<\gamma<1$, with scaled annulus Hölder norms. The ADM factor is $1/(2N\omega)$, and end fluxes are directed towards the corresponding infinity. Compare
\begin{equation*}
       g=W^{4/p}g_0,\quad W>0,\quad W-1=O_{2,\gamma}(r^{-p}),\qquad
       G=(p/2)E^\flat_g=O_{1,\gamma}(r^{-p-1}).
\end{equation*}
Use smooth data with integrable scalar curvature and integrable divergence of the electric field $E$. Write $m_i^0,m_i$ for the original and new masses, $Q_i$ for the flux of $E$ in $g$ divided by $\omega$. Require the condition of McCormick~\cite[Theorem B]{McC}
\begin{equation*}
                  R_g\ge Np|E|_g^2+2N|\operatorname{div}_g E|.         \tag{2.1}
\end{equation*}
Electrovacuum means equality and zero divergence. Exact potential means $G=d\theta$. All unmarked differential operations, pairings, volumes and fluxes below use $g_0$.

Set $X=d\log W$ and $Y_\pm=X\pm G$. Conformal transformation of scalar curvature and divergence gives
\begin{equation*}
 S=-\operatorname{div}X-|X|^2-|G|^2,\quad
 D=\operatorname{div}G+2\langle X,G\rangle,\quad
 S\ge |D|.
\end{equation*}
Indeed $S=W^{4/p}(p R_g/(4N)-p^2 |E|_g^2/4)$ and $D=W^{4/p}(p/2)\operatorname{div}_g E$. Equivalently
\begin{equation*}
             s_\pm=-\operatorname{div}Y_\pm-|Y_\pm|^2=S\mp D\ge0 .
\end{equation*}
With $\Phi_i$ the limiting flux divided by $p\omega$, the end quantities are
\begin{equation*}
 r_i^\pm=-\Phi_i(Y_\pm)=(m_i-m_i^0\mp Q_i)/2 .                       \tag{2.2}
\end{equation*}
This follows from the ADM transformation $m_i-m_i^0=-2\Phi_i(dW)$ and flux transformation by $W^2$ for a fixed one-form. In particular the feasible set is convex in $(\log W,G)$ with affine charges and masses. For completeness, write the physical scalar constraint in divergence variables. The conformal scalar identity and the density of the electric vector are
\begin{equation*}
 R_g=-\frac{4N}{p} W^{-1-4/p}\Delta W,\qquad
 E\,dV_g=\frac2p W^2G^\sharp\,dV_0.
\end{equation*}
The index on $G$ is raised with $g_0$. The second formula, interpreted as a vector density, proves the flux law without discarding any derivative of $W$. In the ADM integral the leading contribution of the conformal multiplier to the normal integrand is $-(4N/p)\partial_\nu W$. Products with $g_0-\delta$ have integrals $O(r^{-\tau})$ and nonlinear terms in $W-1$ have integrals $O(r^{-p})$. This proves (2.2). The bounds on $G$ and $dW$ imply square integrability. Thus $s_\pm$ are integrable, and the integrated slack identities justify all limiting fluxes even when the divergence has no improved pointwise decay beyond $O(r^{-n})$.

To see the convexity assertion, interpolate two pairs linearly in $\log W$ and $G$. For either sign the slack of the interpolation is the average with the same weights plus
\begin{equation*}
       t(1-t)|Y_\pm^{(0)}-Y_\pm^{(1)}|^2 .
\end{equation*}
This is nonnegative and integrable. The conformal weights of the interpolants are bounded above and below by positive constants for each fixed pair, so the scalar and divergence integrability conditions follow. The fluxes in (2.2) are affine since replacing $dW$ by $d\log W$ and $W^2G$ by $G$ has vanishing effect on their limits.

A normalized conformal change also preserves the off-diagonal response of the conformal Laplacian. More precisely its solution with limit one at end $j$ and zero at the other ends transforms from $h_j$ to $h_j/W$ by conformal covariance. At each other end $h_j$ already decays, so the extra term in $d(h_j/W)$ has zero limiting flux. This is the off-diagonal response used below.

\subsection{Harmonic data and elliptic facts}

Use the end harmonic functions $h_i$ on $g_0$, with limit one at $i$ and zero elsewhere. Then $\sum h_i=1$, $0<h_i<1$ and $c_{ij}=-\Phi_i(dh_j)>0$ for $i\ne j$. Symmetry follows by parts and the normalized flux matrix is the graph Laplacian with conductances $c_{ij}$. We give the analytic details here.

For clarity, on functions vanishing at all ends the scalar Laplacian is an isomorphism from $C^{2,\gamma}_{-\sigma}$ to $C^{0,\gamma}_{-\sigma-2}$ for $p/2<\sigma<p$, using supremum norms weighted by $r^\sigma$ after rescaling each annulus to unit size in the domain, and analogously in the range. Here are details. Solve on truncations with zero boundary values. On each tail $-\Delta r^{-\sigma}\ge c r^{-\sigma-2}$, so the weighted supremum is bounded by a constant times the source norm and the supremum on a fixed compact core. The latter is controlled by the source norm by contradiction. Otherwise normalize it to one and pass by local estimates to a nonzero global harmonic function decaying at all ends, impossible by the maximum principle. This argument along truncations tending to infinity and interior Schauder estimates give the asserted inverse by exhaustion, with scaled estimates on annuli. Correct smooth functions constant at infinity by this inverse to obtain $h_i$.

If the right hand side decays as $O_{0,\gamma}(r^{-n-\epsilon})$, $\epsilon>0$, the solution on each end has expansion $b r^{-p}+O_{2,\gamma}(r^{-p-\eta})$ for some $\eta>0$. Choose $\sigma$ close to $p$ so $\tau+\sigma>p$. The Euclidean Laplacian then has the same improved decay with possibly smaller $\epsilon$. Cut the function off inside the end and apply the Euclidean Newton potential. Its monopole expansion follows by splitting the integral at $|y|=|x|/2$, using the finite moment of any order $0<\eta<\min(1,\epsilon)$ inside and direct integration outside. The harmonic discrepancy decays and is zero. Scaled estimates give the derivatives. This also proves continuous dependence of the leading coefficients on the weighted solution and improved source, by the integral formula. Positivity of the coefficient of $h_j$ on other ends follows by comparison with a small multiple of $r^{-p}+r^{-p-\eta}$ there, reducing $\eta$ below $\tau$.

For $G=d\theta$, the decay gives finite end limits $\theta_i$. In electrovacuum $A=W e^\theta,B=W e^{-\theta}$ are harmonic because $Y_\pm$ are their logarithmic derivatives and $s_\pm=0$. Thus
\begin{equation*}
     A=\sum_i a_i h_i,\qquad B=\sum_i b_i h_i,\qquad
     a_i=e^{\theta_i},\quad b_i=a_i^{-1}.
\end{equation*}
Conversely these formulas with $W=\sqrt{AB}$ and $G=\tfrac12 d\log(A/B)$ give electrovacuum. Substituting in (2.2) gives
\begin{equation*}
 Q_i=2\sum_{j\ne i}c_{ij}\sinh(\theta_i-\theta_j),\qquad
 m_i=m_i^0+2\sum_{j\ne i}c_{ij}(\cosh(\theta_i-\theta_j)-1).            \tag{2.3}
\end{equation*}
The charge equations have exactly one solution modulo constants. Indeed minimize
$2\sum_{i<j}c_{ij}\cosh(\theta_i-\theta_j)-\sum_i Q_i\theta_i$
on $\sum_i\theta_i=0$. This is coercive with positive definite Hessian there, and the charges sum to zero. In particular the end charge map has invertible differential on that hyperplane.

\textbf{Theorem 2.1.} On any scalar-flat reference as specified above and for every charge vector of sum zero, there is a unique exact-potential electrovacuum solution in the normalized conformal class. Write $\theta_i$ for its end potentials in the normalization above.

\par\smallskip\noindent $\bullet$\enspace This solution minimizes the sum of all ADM masses exactly when the $\theta_i$ take at most \textbf{two distinct values}. If so it is the unique minimizer even with signed sources.
\par\smallskip\noindent $\bullet$\enspace More generally, for nonconstant end potentials, the exact set of positive weights $w$ for which it minimizes $\sum_i w_i m_i$ is the positive part of the linear span
\begin{equation*}
                       w_i=\alpha e^{2\theta_i}+\beta e^{-2\theta_i}.
\end{equation*}
The coefficients themselves need not be positive. For constant end potentials all positive weights work.
\par\smallskip\noindent $\bullet$\enspace For every other positive weight vector there is a smooth electrovacuum deformation preserving \textbf{each end charge} with strictly negative first derivative of weighted mass. The curl of the electric one-form may be confined to any preassigned nonempty open set.

\subsection{The supporting weights}

Let $(Y_+^*,Y_-^*)$ denote the exact solution. Take positive multipliers
\begin{equation*}
                  u=\alpha A^2+kAB,\qquad v=\beta B^2-kAB .
\end{equation*}
If $w_i=\alpha a_i^2+\beta b_i^2>0$, choose
\begin{equation*}
                  \max_i(-\alpha a_i^2)< k <\min_i(\beta b_i^2).
\end{equation*}
For nonnegative coefficients the interval is nonempty, and if one coefficient is negative both relevant extrema occur at the same extreme ratio $a_i/b_i$, so positivity again suffices. Since $A/B$ is a weighted average of these ratios, $u,v$ are uniformly positive throughout. Their end limits satisfy $u_i+v_i=w_i$.

For any competitor with the same charges one has
\begin{equation*}
 \frac{p\omega}{2}\sum_i w_i(m_i-m_i^*)=
 \int_M u(s_++|Y_+-Y_+^*|^2)+v(s_-+|Y_--Y_-^*|^2).                 \tag{2.4}
\end{equation*}
Indeed integrating $-\operatorname{div}Y_+$ with weight $u$ gives boundary contribution $p\omega\sum u_i r_i^+$ when the integrand is written as $u(s_++|Y_+|^2)-du\cdot Y_+$. Use the same identity for the minus sign and subtract the exact solution. Both linear coefficients $2uY_+^*-du$ and $2vY_-^*-dv$ equal $k(B\,dA-A\,dB)$, divergence free. Their combined pairing with $2d\log(W/W^*)$ integrates to zero by end decay. This proves (2.4) and strict uniqueness, since the normalization fixes $W$ once its logarithmic derivative is fixed.

For constant $\theta_i$ the solution is $W=1,G=0$. Take $u=v=\tfrac12\sum_i w_i h_i$. The common linear coefficient is again divergence free, so (2.4) holds for arbitrary positive weights.

\subsection{Curl variations and necessity}

Fix any nonempty open set $\Omega$ and a smooth one-form $Z$ supported in a compact subset of $\Omega$. At small real $t$ solve for positive functions $A_t,B_t$ with end values $a_i,b_i$ and equations
\begin{equation*}
 \Delta A_t+2t Z\cdot dA_t+(t\operatorname{div}Z+t^2 |Z|^2)A_t=0,
\end{equation*}
and the same with $-t$ for $B_t$. Subtract the harmonic extensions of the end values and use the bounded inverse in Section 2. The perturbation is small in operator norm and compactly supported in space. Thus the solutions exist smoothly in $t$ and the end values, and positivity follows from uniform closeness. The improved expansions hold since the functions are harmonic outside the support. Put
\begin{equation*}
     Y_+(t)=d\log A_t+tZ,\qquad Y_-(t)=d\log B_t-tZ .
\end{equation*}
These have $s_\pm=0$ and half their sum is $d\log\sqrt{A_tB_t}$. Hence they give electrovacuum with the required normalization. In particular the charges sum to zero. Vary the $\theta_i$ smoothly with $t$ to restore each charge exactly, possible by (2.3) and the implicit function theorem. The resulting electric curl is $dG=t\,dZ$.

Suppose the first variation of the weighted mass vanishes on all these charge-preserving curves. Otherwise reversing the sign of $t$ gives the desired strict descent. By Lagrange multipliers there are constants $u_i+v_i=w_i$, with no sign condition at this point, for which the first variation of
\begin{equation*}
                      \sum_i (u_i r_i^++v_i r_i^-)
\end{equation*}
vanishes already with the end parameters held fixed for every $Z$. In detail, choose the multiplier of the charge vector to cancel the derivative of half the objective in the $\theta$ variables, using the invertible derivative in (2.3). The derivative along a corrected curve is then just the partial derivative in $t$. The multiplier is independent of $Z$, and (2.2) expresses this linear combination in the indicated form.

Let $H,K$ be harmonic with limits $u_i/a_i,v_i/b_i$ respectively. At fixed end parameters $A'_0$ has zero end limits and satisfies
$\Delta A'_0=-2Z\cdot dA-A\operatorname{div}Z$.
Testing against $H$, using the fluxes in (2.2), gives
\begin{equation*}
 p\omega\sum_i u_i (r_i^+)'=\int_M Z\cdot(H\,dA-A\,dH).
\end{equation*}
The corresponding formula for $B$ has opposite sign. Hence on $\Omega$
\begin{equation*}
                         A^2 d(H/A)=B^2 d(K/B).                        \tag{2.5}
\end{equation*}
Suppose $A/B$ is nonconstant. Its differential is nonzero somewhere in $\Omega$ by unique continuation for the harmonic difference $B-c A$. Use a smaller chart with coordinate $z=B/A$. Taking an exterior derivative of (2.5) after division by $B^2$ gives $dz\wedge d(H/A)=0$. Thus $H/A=F(z)$ locally. Both $H/A$ and $z$ solve $\operatorname{div}(A^2 df)=0$, so $F''=0$ there. Consequently $H=\alpha A+k B$, and (2.5) gives $K=\beta B-k A$. Unique continuation for harmonic functions extends both equalities to the whole connected manifold by Aronszajn~\cite{Aronszajn}. Taking end limits gives $w_i=\alpha a_i^2+\beta b_i^2$. Finally, the constant weights one admit this representation for two distinct values of $a_i^2$, by linear interpolation of $\alpha x^2+\beta=x$ at the two arguments. Three distinct arguments are impossible by the degree. This proves Theorem 2.1.

For example, take $g_0=(1+\sum_{j=1}^{l-1} w'_j |x-x_j|^{-p})^{4/p}\delta$ on Euclidean space punctured at distinct $x_j$, with positive $w'_j$. Its harmonic end functions are the individual summands, including the constant, divided by the full sum. Thus the preceding harmonic construction gives the charged Brill--Lindquist family in dimension three~\cite{BL,SA}. With three ends take potentials $-t,0,t$, $t>0$, and charges as in (2.3). There is strict descent at every such point, even as $t$ tends to zero. The deformations preserve the punctures and off-diagonal response.

\section{Exact potentials with distributed sources}

For real numbers $\theta_i$ set
\begin{equation*}
 q_i(\theta)=2\sum_{j\ne i}c_{ij}\sinh(\theta_i-\theta_j),\qquad
 b_i(\theta)=m_i^0+2\sum_{j\ne i}c_{ij}(\cosh(\theta_i-\theta_j)-1).
\end{equation*}
Indices run over all ends. The tests below are convex inequalities in $\theta$, invariant under translation.

\textbf{Theorem 3.1.} For prescribed masses $m_i$ and end charges $Q_i$ with no restriction on their sum, the exact-potential class is feasible precisely when some $\theta$ gives
\begin{equation*}
             m_i-b_i(\theta)\ \ge\ |Q_i-q_i(\theta)|                  \tag{3.1}
\end{equation*}
and, for each of the two signs separately, the vector
\begin{equation*}
        (m_i-b_i(\theta))\pm(Q_i-q_i(\theta))
\end{equation*}
is either identically zero or everywhere strictly positive. The realization can have compactly supported divergence and scalar curvature surplus over the electric term. One may prescribe the end potentials $\theta$ themselves whenever they pass this test.

For positive weights $w_i$ the exact infimum of weighted mass is
\begin{equation*}
         \min_{\theta\bmod\mathbb R}\sum_i w_i
                      \big(b_i(\theta)+|Q_i-q_i(\theta)|\big).        \tag{3.2}
\end{equation*}
It is attained precisely if a minimizing $\theta$ has residuals $Q_i-q_i(\theta)$ all zero, all strictly positive or all strictly negative. In particular at zero total charge only electrovacuum can attain it.

\textbf{Proof.} With $G=d\theta$ put $A_\pm=W e^{\pm\theta}$. By Section 2.1 the signed inequalities amount to $-\Delta A_\pm\ge0$. Conversely any two smooth positive superharmonic functions with reciprocal limits $e^{\pm\theta_i}$ and the specified decay give the required data by taking $W=\sqrt{A_+A_-}$ and half the logarithmic differential of their ratio. Here require integrable Laplacians, automatic in the forward direction by (2.1) and the boundedness of the factors. The reference harmonic interpolants give exactly $(b,q)$ by (2.3).

Put $\mu_\pm=-\Delta A_\pm$. Green's identity with the harmonic measures $h_i$ of the ends gives
\begin{equation*}
       m_i-b_i(\theta)\mp(Q_i-q_i(\theta))
           =\frac{2e^{\mp\theta_i}}{p\omega}\int_M h_i\mu_\pm .       \tag{3.3}
\end{equation*}
Indeed subtract the harmonic interpolants, whose end limits are the same. The flux at $i$ of the difference is minus the integral, and its logarithmic flux change acquires the reciprocal end value. This proves necessity since every $h_i$ is strictly positive.

For any strictly positive target moment vector choose a unit-integral smooth bump sufficiently far out each end. Their $h_i$ moment matrix approaches the identity, so its inverse applied to the target is strictly positive. Take the corresponding nonnegative linear combination. For a zero target take zero source. Solve the two Poisson equations independently by the weighted inverse of Section 2.2, adding the harmonic interpolants. The added terms are nonnegative by the maximum principle, with the required asymptotic expansions. This proves sufficiency.

For (3.2), the right side is attained as a finite-dimensional minimum, since it is continuous and coercive modulo common translation by positivity of all edge and objective weights. Each summand is the maximum of two convex functions, by $\cosh x\pm\sinh x=e^{\pm x}$. For any chosen $\theta$ set $m_i$ to the lower endpoint in (3.1) plus a common strictly positive error. Both vectors are strictly positive. Letting the error decrease proves (3.2). At attainment each inequality must be sharp, giving exactly the residual sign alternatives by (3.3). Conversely each listed alternative permits all the lower endpoints simultaneously. This proves the theorem.

\section{Global response to strict prices}

Write $a_i=m_i-m_i^0$ for the increments from now on. When using the harmonic factors from Section 2 we indicate the end labels explicitly by exponentials to avoid confusion with the mass vector. For $w_i>0$ define
\begin{equation*}
 I_w(Q)=\inf_{\text{charge } Q} w\cdot a,\qquad
 B(w,\lambda)=\inf_{a,Q}(w\cdot a-\lambda\cdot Q)
\end{equation*}
over the full admissible class, with all charges free in the second infimum. A price is the dual variable of a charge. The price box is the product of the intervals $[-w_i,w_i]$. Use $N=n-1$ as before.

\subsection{The response and duality theorems}

\textbf{Theorem 4.1.} For every $w_i>0$ and $|\lambda_i|<w_i$ there exists precisely one positive pair $W,L$ and real $V$ solving
\begin{equation*}
 \begin{gathered}H=L/W,\qquad G=\frac{dV}{2H},\qquad \operatorname{div}((W^2/H)dV)=0,\\
 \Delta W=-W|G|^2,\qquad \Delta L=3L|G|^2\end{gathered}                                    \tag{4.1}
\end{equation*}
with end values $(1,w_i,\lambda_i)$ for $(W,L,V)$ and differences from the limits $O_{2,\gamma}(r^{-p})$. Its data are electrovacuum, i.e. divergence free with equality in the curvature inequality. They uniquely minimize $w\cdot a-\lambda\cdot Q$ over all admissible data with charges free. The solution is real analytic in the parameters in the weighted spaces below. For fixed weights the charge response is injective modulo adding a constant to all prices, with positive definite derivative on the space of differences.

Write $(a(w,\lambda),q(w,\lambda))$ for this response and $B(w,\lambda)=w\cdot a(w,\lambda)-\lambda\cdot q(w,\lambda)$.

\textbf{Theorem 4.2.} For every $Q\in\mathbb R^l$ the infimum $I_w(Q)$ of $w\cdot a$ at charge $Q$ is
\begin{equation*}
 \begin{aligned}
 I_w(Q)
 &=\sup_{|\lambda_i|<w_i}\big\{B(w,\lambda)+\lambda\cdot Q\big\}\\
 &=\inf_{|\lambda_i|<w_i}
    \left\{w\cdot a(w,\lambda)+\sum_i w_i|Q_i-q_i(w,\lambda)|\right\}. \end{aligned}\tag{4.2}
\end{equation*}
The weights are fixed even in the second formula. Every larger value is attained. The closure of the joint range of $(a,Q)$ is exactly the intersection of the half spaces
\begin{equation*}
            w\cdot a-\lambda\cdot Q\ge B(w,\lambda)
                 \qquad(w>0,\ |\lambda_i|<w_i).
\end{equation*}
Equivalently take the convex hull of the responses with varying weights and prices, add the cone $a_i\ge|Q_i|$, then take the closure. Every interior point is realized. Section 5 treats actual attainment.

\textbf{Corollary.} For unit weights and $\sum Q_i=0$, let $\theta_i$ be the end potentials of the unique exact-potential electrovacuum with charges $Q$. The infimum allowing signed sources but requiring $G$ exact is strictly larger than $I_{\mathbf1}(Q)$ if and only if the $\theta_i$ take at least three distinct values.

\subsection{Calibration}

Use the fields and slacks of Section 2. Each $a_i$ is nonnegative since testing $-\Delta W\ge0$ against $h_i$ gives $a_i=2\int h_i(-\Delta W)/(p\omega)$. For a solution of (4.1) put $c=W^2/H$ and $A=H^2-V^2$. Direct differentiation gives
\begin{equation*}
 \operatorname{div}(W^2 dH)=c|dV|^2,\qquad
              \operatorname{div}(c\,dA)=\operatorname{div}(c\,dV)=0.     \tag{4.3}
\end{equation*}
In particular $A\ge\min_i(w_i^2-\lambda_i^2)>0$. Set $u_\pm=W^2(H\pm V)/2$. Both are uniformly positive. Denote the solution fields by stars. For every competitor,
\begin{equation*}
 \frac{p\omega}{2}\big[w\cdot(a-a^*)-\lambda\cdot(Q-Q^*)\big]
   =\sum_\pm\int_M u_\pm\big(s_\pm+|Y_\pm-Y_\pm^*|^2\big).              \tag{4.4}
\end{equation*}
Indeed $2u_\pm Y_\pm^*-du_\pm$ are equal by $2HG=dV$. Their sum is $L\,dW-W\,dL+2V W^2G$, divergence free by (4.1), with all fields here from the solution. Thus the combined linear term in the integrated squares pairs a divergence-free form with $2d\log(W_{\rm competitor}/W)$, of zero integral by end decay. The boundary terms give the left side. This proves minimality and uniqueness of $W,G$. Given $G$, the equation for $L$ has unique solution by the maximum principle and $V$ is then fixed. The identity still holds when the multipliers tend to zero at some ends.

\subsection{Compactness}

On compact subsets of the parameter domain the maximum principle and (4.3) give
\begin{equation*}
 1\le W,\qquad L\le\max_i w_i,\qquad H\ge\sqrt{\min_i(w_i^2-\lambda_i^2)} .
\end{equation*}
Thus $W,L,H,c$ have two-sided positive bounds and $A,V$ are bounded.

On interior balls and end annuli rescaled to unit size, (4.3) gives local Hölder estimates of exponent $\alpha>0$ for $A,V$ by De Giorgi--Nash. In smaller balls of radius $s$, Caccioppoli applied to $V$ minus its center value gives $\int_{B_s}|dV|^2\le C s^{n-2+2\alpha}$ in the rescaled metric. Thus $|\Delta W|$ satisfies the same bound and $W$ has a uniform local Hölder estimate. Indeed multiply $W$ by a smooth cutoff and use the local Dirichlet Green kernel with interior bounds $C d^{2-n}, C d^{1-n}$ for the kernel and gradient at distance $d$ from the pole. These standard bounds follow on small balls by comparison with a multiple of $r^{2-n}+r^{2-n+\eta}$ for $0<\eta<1$ in linearly normalized coordinates around the pole and interior gradient estimates. The cutoff terms have bounded integral by testing the equation with a cutoff squared times $W$. For points distance $s$ apart the potential from within $2s$ of either is $O(s^{2\alpha})$ by dyadic summation. The remaining difference is bounded by $Cs\sum_{2s\le r\le C}r^{2\alpha-1}$ over dyadic radii, sufficient for any exponent below $\min(2\alpha,1)$.

Now $H=\sqrt{A+V^2}$ and $c$ are Hölder. Interior divergence-form Schauder estimates for (4.3) give first derivative bounds with a positive Hölder exponent. The Poisson equation for $W$ and (4.3) bootstrap to scaled $C^{2,\gamma}$ on smaller sets, since once second derivatives are bounded the nondivergence equations have Lipschitz right sides. See \cite[Chapters 4, 6 and 8]{GT} for the scalar estimates and \cite{GW} for Green function bounds.

For uniform decay, $\int |dV|^2$ is bounded by the Dirichlet principle for $c$ using a fixed interpolation of end values. Integration by parts is justified by the individual falloff. Thus $\int |dW|^2$ is bounded by testing against $W-1$, and similarly $\int |dL|^2$ by testing against $L-\sum w_i h_i$. Along rays Cauchy--Schwarz from infinity gives on a radius $r$ annulus a rescaled $L^2$ bound $O(r^{-p/2})$ for each component minus its limit, using $\int_r^\infty s^{1-n}ds=r^{-p}/p$. The same decay holds in scaled $C^{2,\gamma}$ on smaller annuli. In fact the system has Laplacian principal part with quadratic first derivative terms, hence bounded $C^{0,\gamma}$ first order coefficients when one derivative factor is frozen. Interior $W^{2,q}$ estimates and Sobolev embedding starting at $q=2$, followed by Schauder, give the bound.

Unscaled right sides are uniformly $O_{0,\gamma}(r^{-p-2})$. Subtract harmonic interpolants and apply the scalar weighted inverse for $p/2<\sigma<p$. This gives uniform $O_{2,\gamma}(r^{-\sigma})$ bounds. The equations improve their right sides to $O_{0,\gamma}(r^{-2-2\sigma})$ with $2+2\sigma>n$. The expansion of Section 2.2 gives uniform $O_{2,\gamma}(r^{-p})$ bounds for differences from the limits. Thus solutions after subtracting interpolants are precompact in $C^{2,\gamma}_{-\sigma}$ by smooth interior estimates and the stronger tail decay.

\subsection{Invertibility and continuation}

Divide the last equation by $c$. After subtracting harmonic interpolants this system gives an analytic map on the open set $W,L>0$ in the indicated spaces with range in three copies of $C^{0,\gamma}_{-2-\sigma}$. Its derivative is three Laplacians plus a compact first and zeroth order perturbation. Indeed these terms have at least $r^{-p}$ extra decay and local compactness follows by Hölder embeddings. The index is zero. In more detail, use the product of three copies of $C^{2,\gamma}_{-\sigma}$ for the vanishing remainders. Multiplication by a bounded function having bounded rescaled $C^{k,\gamma}$ norms preserves the corresponding weighted space through order $k$. The inverses of $W,L$ vary analytically by local geometric series about each positive pair with positive limiting constants. In the divided third equation the first order factor is $3d\log W-d\log L$. Each nonlinear remainder has two derivative factors of order $O_{1,\gamma}(r^{-1-\sigma})$ and bounded coefficients. Linearizing at a solution improves at least one of the factors to order $r^{-1-p}$, or leaves a zeroth order variation multiplying two improved derivatives. The operator norm on remote tails of the lower order terms therefore tends to zero. On a compact core, bounded sets in $C^{2,\gamma}$ are relatively compact in $C^{1,\gamma}$ by interpolation, giving the asserted compactness.

For a linearized solution with fixed $w$ and possibly varying $\lambda$, dots denote variations. They have the improved end decay by the same expansion applied to the linearized system. We have
\begin{equation*}
 -\operatorname{div}\dot Y_\pm=2Y_\pm\cdot\dot Y_\pm,\qquad
 \dot C_\pm=2u_\pm\dot Y_\pm+2\dot u_\pm Y_\pm-d\dot u_\pm ,
 \quad C_\pm=2u_\pm Y_\pm-du_\pm .
\end{equation*}
The two $\dot C_\pm$ coincide and their sum is divergence free by differentiating the identities of Section 4.2. Hence $\sum\int\dot C_\pm\cdot\dot Y_\pm=0$, since the sum of the $\dot Y$ is an exact differential with primitive tending to zero. Integrate the $\dot u$ terms by parts and use $\dot u_{\pm,i}=\pm\dot\lambda_i/2$ at infinity to obtain
\begin{equation*}
              2\sum_\pm\int u_\pm|\dot Y_\pm|^2
                        =\frac{p\omega}{2}\dot\lambda\cdot\dot Q .     \tag{4.5}
\end{equation*}
For zero boundary variation the kernel thus has $\dot W=\dot G=0$. Then $\Delta\dot L=3|G|^2\dot L$ gives $\dot L=0$ and $d\dot V=0$ gives $\dot V=0$. This proves invertibility. We detail the boundary terms in (4.5). Pair the two current variations with their respective $\dot Y_\pm$ and sum. The part involving the common current variation is the integral against $2d(\dot W/W)$, so the end terms vanish. In the remaining integrals the term $-d\dot u_\pm\cdot\dot Y_\pm$ gives a volume term $\dot u_\pm\operatorname{div}\dot Y_\pm$, canceling $2\dot u_\pm Y_\pm\cdot\dot Y_\pm$. Moving its boundary term to the other side gives
\begin{equation*}
  p\omega\sum_{i,\pm}
     \frac{\pm\dot\lambda_i}{2}
     \frac{-\dot a_i\pm\dot Q_i}{2}
  =\frac{p\omega}{2}\dot\lambda\cdot\dot Q.
\end{equation*}
Only the variations of the prices enter since the weights are held fixed. To use this argument for a kernel element there is no need to differentiate a pre-existing curve of solutions. Every differentiated identity above follows by substituting a first-order perturbation satisfying the linearized equations, keeping the linear coefficient.

Start at $\lambda=0$ with $W=1,L=\sum w_i h_i,V=0$. Along the segment to the prescribed prices, the analytic implicit function theorem~\cite{KP} gives openness and Section 4.3 gives closedness. This proves existence and analytic dependence, also for fluxes by the improved decay of the equations and the continuous monopole formula of Section 2.2. The quadratic form in (4.5) vanishes only for constant price variations by the same kernel argument. Constant shifts have no effect on $G$. Integration along segments proves injectivity modulo constants. Symmetry follows from $d_\lambda B=-q\cdot d\lambda$, immediate from (4.4) by differentiation.

\subsection{Duality without a compactness assumption at the price boundary}

Let $\mathcal R$ be the joint range. Its closure contains the cone $K=\{(a,Q):a_i\ge |Q_i|\}$. Indeed with end potentials zero take two positive superharmonic functions tending to one with independent compactly supported nonnegative sources, set $W$ to the geometric mean and $G$ to half the logarithmic differential of their ratio. Then $a_i\mp Q_i$ are $2/(p\omega)$ times the source integrals against $h_i$. Each strictly positive target vector is obtainable since unit bumps far out the ends give moment matrices arbitrarily close to the identity. This is the zero-potential construction of Section 3. Thus the range has full dimension, and its closure, being convex and containing the cone, is invariant under addition of $K$ by taking limits of line segments. Its interior belongs to the actual range by approximating the vertices of small enclosing simplices.

Every linear functional bounded below on the range is $w\cdot a-\lambda\cdot Q$ with $w_i\ge|\lambda_i|$. A strict separation by such a functional persists on adding sufficiently little of $\sum a_i$, nonnegative throughout the range. Theorem 4.1 now gives the half-space description by separation. The closed convex hull with the cone in Theorem 4.2 is contained in this set and has exactly the same interior-price infima. The same separation argument proves equality.

For fixed positive $w$ the function $I_w$ is finite, nonnegative, convex and hence continuous. For the convex facts here and in Section 10 see \cite[Sections 6, 11, 23]{Rock}. Since it is at most $\sum w_i|Q_i|$ by the cone construction, any supporting slope at $Q$ belongs to the closed price box (apply the bounds along coordinate rays). Such a slope gives the first formula in (4.2) if closed prices are allowed, with $B$ defined as the linear infimum. Multiplying the slope by $1-\epsilon$ loses arbitrarily little by concavity of $B$ and $B(w,0)=0$. This proves the open version. Convexity and the cone construction also give attainment of every larger value.

Every term of the second infimum is at least $I_w(Q)$ by the slope bound applied at $Q$ and the admissible response at $q$. For the reverse let $f(r)$ be the maximum of $B+\lambda\cdot Q$ on $|\lambda_i|\le r w_i$, $0<r<1$, attained at $\lambda(r)$. It increases to $I_w(Q)$. Since the gradient there is $Q-q$, first order optimality gives
\begin{equation*}
             \lambda(r)\cdot(Q-q)= r\sum_i w_i|Q_i-q_i|=rD_r .
\end{equation*}
The supporting tangent at this price implies $f(s)\le f(r)+(s-r)D_r$ for $0<s<r$. Thus $(1-r)D_r\le f(r)-f(2r-1)\to0$ as $r\uparrow1$. The corresponding term of the second infimum is $f(r)+(1-r)D_r$. This proves (4.2).

\subsection{The potential gap}

Write $c_{ij}=-\Phi_i(dh_j)>0$ for $i\ne j$. By Section 2.2 the exact-potential electrovacuum with labels $\theta$ has
\begin{equation*}
 q_i^\theta=2\sum_{j\ne i}c_{ij}\sinh(\theta_i-\theta_j),\qquad
 a_i^\theta=2\sum_{j\ne i}c_{ij}(\cosh(\theta_i-\theta_j)-1).
\end{equation*}
The map from labels modulo constants to neutral charges is bijective by strict convexity and coercivity of the corresponding cosh energy minus the linear charge pairing. For unit weights the infimum with $G$ exact is the minimum over labels of
$\sum a_i^\theta+\sum |Q_i-q_i^\theta|$
by Theorem 3.1.

Suppose this equals $I_{\mathbf1}(Q)$, and take minimizing labels. The slope bound forces the labeled solution itself to minimize at $q^\theta$. By Theorem 2.1 it has at most two levels. In that case Section 2.3 gives strictly positive multipliers with end sums one. Their end differences give prices strictly inside the box supporting $I_{\mathbf1}$ at $q^\theta$ by the same integrated identity (4.4), retaining the charge term.

Every other support there agrees with these prices on neutral directions. Indeed $I_{\mathbf1}$ restricted to neutral charges touches the smooth upper bound $\sum a_i^{\theta(q)}$ from below at $q^\theta$, so any subgradient agrees with its differential on those directions. Now a supporting slope at $Q$ has to support also at $q^\theta$ and pair with $Q-q^\theta$ to give its full $\ell^1$ norm, by equality and the slope bound. Since the difference is neutral and there is an interior price giving the same pairing, it vanishes. Conversely the two-level solution at $Q$ minimizes among all fields by Theorem 2.1. This proves the corollary.

\section{Rigidity at realized boundary points}

The closure calculation leaves the question of actual realization on a supporting hyperplane. Here $\theta$ indexes the harmonic pair from Section 2 and $(a^\theta,q^\theta)$ denotes its increments and charges.

\textbf{Theorem 5.1.} A realized point belongs to the boundary of the joint range of $(a,Q)$ exactly when it occurs in one of the following two families.

\par\smallskip\noindent\textbf{(1)}\enspace Choose $w_i>0$, $\epsilon=\pm1$ and $\theta_i=(\epsilon/2)\log w_i$. With the notation of Section 4.6 the points are
\begin{equation*}
                    (a,Q)=(a^\theta+t,q^\theta+\epsilon t)
\end{equation*}
where $t$ is zero or strictly positive in every coordinate. Their realizing fields have $Y_\epsilon=d\log A$ for $A=\sum\sqrt{w_i}h_i$.
\par\smallskip\noindent\textbf{(2)}\enspace Electrovacuum data solving (4.1) with $W,L>0$ on $M$, end values $(1,w_i,\lambda_i)$ satisfying $w_i\ge|\lambda_i|$, $w\ne0$, and $H>|V|$ on $M$. Require Section 2's falloff for $W,G$ and $O_{2,\gamma}(r^{-p})$ convergence for $L,V$. Each such supporting functional has a unique realizing field and metric at its minimum.

In particular every realized point with genuine sources outside the first family is \textbf{interior}, permitting arbitrary sufficiently small simultaneous changes of all charges and masses. This concerns the finite-dimensional range, with no locality condition on the new data.

For fixed positive $w$, the infimum $I_w(Q)$ is attained precisely in case 1 or 2 with those same weights and charges. In particular at nonzero total charge only case 1 with $t>0$ can attain it. For equal weights this requires all charges strictly of one sign. Otherwise at nonzero total charge and equal weights the attainable weighted range is the open interval above (4.2).

\subsection{Sufficiency and the exceptional faces}

The integrated identity (4.4) applies immediately in case 2, including vanishing limits of $L$. Positivity in the interior gives uniqueness. In case 1 completing just one square gives
\begin{equation*}
 \tfrac{p\omega}{2}w\cdot(a-\epsilon Q)
 =\int A^2(s_\epsilon+|Y_\epsilon-d\log A|^2)-\int |dA|^2 .
\end{equation*}
Indeed integrate the divergence term using $d(A^2)=2A\,dA$. Equality at the lower bound is equivalent to $Y_\epsilon=d\log A$, since $A$ is harmonic. Then $Y_{-\epsilon}=d\log(W^2/A)$ with $W^2/A$ superharmonic and tending to $1/\sqrt{w_i}$. Taking the harmonic interpolant for this other factor gives the labeled solution. Adding a superharmonic correction with zero limits gives exactly the stated alternatives for $t$ by the strictly positive harmonic measures and the independent bump construction of Section 3. This proves the claim, including rigidity of the first factor for every realization.

\subsection{Variations of the sources}

A realizing pair on the boundary minimizes $w\cdot a-\lambda\cdot Q$ for some $w_i\ge|\lambda_i|$, $w\ne0$, by supporting hyperplanes and the cone in Section 4. A minimizer at fixed $Q$ and positive weights also minimizes such a functional with exactly those weights by a subgradient of $I_w$. Put
\begin{equation*}
 F=W^2 G,\qquad \rho=-W\Delta W-W^{-2}|F|^2,\qquad
       \mu_\pm=(\rho\pm\operatorname{div}F)/2\ge0 .
\end{equation*}
Thus $\rho$ is integrable, smooth and $O_{0,\gamma}(r^{-n})$. Use the equations
\begin{equation*}
 \Delta W+W^{-3}|F|^2+W^{-1}\rho=0,\qquad
 \Delta L=P L,\qquad P=3|G|^2+W^{-2}\rho ,
\end{equation*}
with $L$ tending to $w_i$. It is positive throughout by the maximum principle.

On functions tending to zero, $\Delta-P$ has a bounded inverse in the weights $p/2<\sigma<p$ of Section 2, by compact perturbation and the maximum principle. Correct the harmonic interpolant of $w$ using this inverse to obtain $L$. Vary $F$ by $tZ$ with $Z$ smooth, $O_{1,\gamma}(r^{-p-1})$, of compactly supported divergence, and $\rho$ by $t\eta$ with smooth compactly supported $\eta$. Provided the new densities remain nonnegative, solving for $W$ near the original one by the implicit function theorem gives admissible fields. The derivative in $W$ is exactly $\Delta-P$. Here $\rho$, even before improvement, belongs to $C^{0,\gamma}_{-2-\sigma}$ since $n>2+\sigma$. It is integrable because the scalar bound controls both the squared field and the absolute divergence. For a fixed variation $(Z,\eta)$ the terms $|F+tZ|^2$ and $\rho+t\eta$ are differentiable in $L^1$ as well as in the weighted spaces. Inversion of the positive scalar is continuous locally in the uniform norm. Consequently the family of Poisson sources for $W$ is differentiable in $L^1$ without any assumption about the integrability of $r^{-n}$. In particular the formula for each derivative of the mass can be established by differentiating the harmonic-measure integral rather than interchanging a derivative with an uncontrolled limit of surface integrals.

Each Poisson right side for $W,L$ is integrable and $O_{0,\gamma}(r^{-n})$. After cutting off on an end, replacing $\Delta$ by the Euclidean Laplacian adds terms of strictly faster decay since $\sigma+\tau>p$. The Newton potential is $O(r^{-p})$ by integrability away from the ball of radius $r/2$ about the evaluation point and the pointwise bound inside it. Scaled Schauder gives the derivatives. The same holds for the first variation. End fluxes differentiate by testing the right sides against $h_i$, since they depend differentiably in $L^1$ by the displayed formulas.

With $H=L/W$, Green's identity against $L$ gives
\begin{equation*}
 \tfrac{p\omega}{2}\delta(w\cdot a-\lambda\cdot Q)
     =\int(2HG\cdot Z+H\eta)-p\omega\sum_i\lambda_i\Phi_i(Z).         \tag{5.1}
\end{equation*}
Both signs are allowed for every divergence-free $Z$ with $\eta=0$. Thus $2HG=dV$ globally. Indeed compactly supported divergence-free tests in coordinate balls give closedness by testing against divergences of antisymmetric tensors. Every embedded oriented loop has zero period by pairing against a smooth divergence-free flux in a thin tube. Use a transverse radial bump of integral one times the coordinate vector along the loop divided by the volume density, with constant orthogonal gluing of the normal frame. These tests converge to integration along the loop. General loops can be perturbed to embedded ones in dimension at least three.

The decay of $dV$ gives finite end limits with differences $O_{2,\gamma}(r^{-p})$. Testing (5.1) with $Z=dh_j$ shows that the differences of these limits from $\lambda_i$ are constant in $i$, since the end flux matrix has only constants in its kernel by the Dirichlet identity. Normalize $V$ to have precisely these prices as limits.

Now vary $\mu_+,\mu_-$ independently by smooth compactly supported increments $\xi_+,\xi_-$. Take $\eta=\xi_++\xi_-$ and solve $\Delta f=\xi_+-\xi_-$ with zero limits, using $Z=df$. Integrating (5.1) by parts gives the first variation up to its positive factor as
\begin{equation*}
                    \int (H-V)\xi_+ +(H+V)\xi_- .
\end{equation*}
Nonnegative increments are always allowed for positive time. On the respective positive sets both signs are allowed locally. Consequently
\begin{equation*}
               H\ge|V|,\qquad (H-V)\mu_+=(H+V)\mu_-=0 .
\end{equation*}

\subsection{No partial contact}

The equations and $2HG=dV$ imply
\begin{equation*}
 \operatorname{div}(W^2 d(H\pm V))
   \mp (W^2/H)dV\cdot d(H\pm V)=2H(\rho\pm\operatorname{div}F).
\end{equation*}
For example, one has
\begin{equation*}
 \begin{split}
 \operatorname{div}(W^2dH)&=4HW^2|G|^2+2H\rho,\\
 W^2dV&=2HF .
 \end{split}
\end{equation*}
In the sum and difference equations the drift cancels both the quadratic term and the product $2F\cdot dH$. This cancellation is local and requires no positive uniform lower bound on $H$ at infinity.

Near any zero of $H-V$, strict positivity of $H+V$ forces $\mu_-=0$. Thus the minus equation is homogeneous there. Its nonnegative solution vanishes on a neighborhood by the strong minimum principle. The same holds for $H+V$. By connectedness either both are strictly positive or $V=\epsilon H$ throughout for one sign.

If both are positive the two densities vanish, giving exactly case 2. Otherwise $\mu_{-\epsilon}=0$, $G=\epsilon\,d\log H/2$ and $Y_\epsilon=d\log\sqrt{WL}$. Since $s_\epsilon=2\mu_{-\epsilon}/W^2=0$, $\sqrt{WL}$ is the harmonic function with limits $\sqrt{w_i}$. None can vanish, since $Y_\epsilon$ is integrable along each ray to infinity, so its logarithmic primitive has a finite limit. This proves case 1 with the same weights and completes the classification.

\section{Compactness at limiting prices}

We now allow the prices to reach the boundary while all weights remain positive. Call a corner mixed if every price saturates and both signs occur. Keep the notation
\begin{equation*}
 H=L/W,\quad c=W^2/H,\quad A=H^2-V^2,
 \qquad u_\pm=W^2(H\pm V)/2.
\end{equation*}

\textbf{Theorem 6.1.} Except at mixed corners the system (4.1) has a unique solution with positive $W,L$ in the decay class of Section 4. It furnishes a minimizing electrovacuum for $B$. With even one unsaturated price the solution has $A>0$ at finite points and is the unique minimizer. At same-sign corners other minimizers may occur. At a mixed corner there is no solution and no minimizer, and the corner cannot support $I_w$ at a finite charge. Away from mixed corners the formulas for the response and its derivative in Section 4 extend analytically up to the faces, with the same positivity on price differences. Extension across the box concerns the equations only.

\subsection{A weighted iteration without a dimension restriction}

For an interior solution use
\begin{equation*}
 \begin{gathered}X=d\log W,\quad Y_\pm=X\pm G,\quad A=H^2-V^2,\\
 u_\pm=W^2(H\pm V)/2,\quad d_\pm=\sqrt{u_\pm},\quad
 m=\frac{u_+u_-}{u_++u_-}.\end{gathered}
\end{equation*}
Here $d_\pm$ are functions. We write $d$ without a subscript for the differential. By Section 4.2, $A>0$, $\operatorname{div}(c\,dA)=0$ and the two forms $2u_\pm Y_\pm-du_\pm$ coincide and are divergence free. Call the common form $J$. Since $4u_+u_-=W^4 A$, division by $u_\pm$ and addition give
\begin{equation*}
 J=-m\,d\log A,\qquad
 \Delta d_\pm=-\frac{|J|^2}{4 d_\pm^3}.                              \tag{6.1}
\end{equation*}
For the latter formula take either $u=u_\pm$ and $Y=Y_\pm$. Differentiating the current gives $\Delta u=2\,du\cdot Y-2u|Y|^2$. Therefore
\begin{equation*}
       4u^{3/2}\Delta\sqrt u=2u\Delta u-|du|^2
                           =-|du-2uY|^2 .
\end{equation*}
The logarithmic identity follows separately from
\begin{equation*}
 J(1/u_++1/u_-)=4X-d\log(u_+u_-).
\end{equation*}
In particular the coefficient in the logarithmic equation is the harmonic combination $m$ of the multipliers. Replacing it by their sum without a comparison estimate would not justify the iteration. Thus for $D=d_++d_-$ we have
\begin{equation*}
 0\le-\Delta D\le\tfrac14 D|d\log A|^2,\qquad
                         |d_+-d_-|\le \max_i\sqrt{w_i}.              \tag{6.2}
\end{equation*}
Indeed $m\le d_\pm^2$, and the difference satisfies $\Delta(d_+-d_-)=P(d_+-d_-)$ with $P\ge0$ by monotonicity of $-s^{-3}$. On any compact region where both $d_\pm$ have a uniform positive lower bound and weights stay bounded, (6.2) gives $m\asymp D^2$.

\textbf{Local estimate.} Under these last bounds, for any positive spatial constant $K$ put $z=(K^4 A)^{-1}$. If $\int m z^{2\beta_0}$ is uniformly bounded on a relatively compact coordinate ball for some fixed $\beta_0>0$, then $z$ is uniformly bounded on the half ball.

Indeed $\operatorname{div}(m\,d\log z)=0$. Testing with $\eta^2 z^{2\beta}$ and using Cauchy--Schwarz gives for every $\beta>0$ and compactly supported smooth cutoff $\eta$
\begin{equation*}
     \int\eta^2 m z^{2\beta}|d\log z|^2
                    \le\beta^{-2}\int m z^{2\beta}|d\eta|^2 .
\end{equation*}
The following identity is the reason for keeping the multiplier square roots:
\begin{equation*}
 \int |d(D\eta z^\beta)|^2
 =\int D^2|d(\eta z^\beta)|^2
           +\int (-D\Delta D)\eta^2 z^{2\beta}.
\end{equation*}
By (6.2) and the test estimate, the right side is bounded by a fixed constant times $\int m z^{2\beta}|d\eta|^2$ for all $\beta\ge\beta_0$. Let $\chi=n/(n-2)$. Since $D^{2\chi}\ge c_0 m$ on this ball, the local Sobolev inequality~\cite[Chapter 5]{Evans} gives
\begin{equation*}
       \left(\int \eta^{2\chi} m z^{2\beta\chi}\right)^{1/\chi}
                         \le C_0\int m z^{2\beta}|d\eta|^2 .
\end{equation*}
Use exponents $\beta_0\chi^j$ and radii decreasing to half the initial radius with gaps proportional to $2^{-j}$. The logarithms of the iteration factors are bounded by $C(1+j)\chi^{-j}$ after taking roots, proving the estimate. This uses ordinary local Sobolev only. There is no a priori upper bound on $m$.

\subsection{Compactness at a face}

Take interior parameters approaching a boundary point with some $|\lambda_j|<w_j$ and all weights positive. By (6.1) the $d_\pm$ dominate the harmonic interpolants of their end values, hence uniformly dominate a positive multiple of $h_j$. In particular they have the compact lower bounds just used. The calibrated and separate squares give
\begin{equation*}
               \sum_\pm\int u_\pm |Y_\pm|^2
                =-\frac{p\omega}{2} B(w,\lambda)\le C.               \tag{6.3}
\end{equation*}
For the equality use (4.4) with the reference metric and zero field as competitor. For the upper bound take $b_\pm$ harmonic with end values $\sqrt{(w_i\pm\lambda_i)/2}$. For any competitor integration by parts gives
\begin{equation*}
 \begin{aligned}
 &\tfrac{p\omega}2(w\cdot a-\lambda\cdot Q)\\
 &\quad=\sum_\pm\int
     \big(b_\pm^2s_\pm+|b_\pm Y_\pm-db_\pm|^2-|db_\pm|^2\big).
 \end{aligned}                                                     \tag{6.4}
\end{equation*}
This works even for zero end values. The two Dirichlet energies are bounded since harmonic interpolation is linear in finitely many bounded numbers. Thus $\int |X|^2$ is bounded on a fixed tail of $j$. Integration along rays from infinity gives an $L^2$ bound for $\log W$ on a fixed annulus since $\int_r^\infty s^{1-n}ds=r^{-p}/p$. On compact sets testing $-\Delta\log W=|X|^2+|G|^2$ with squared cutoffs bounds the local gradient. Poincaré on connected compact domains then gives local $L^2$ bounds on $\log W$.

Since $W$ is positive superharmonic, the weak Harnack inequality now gives uniform local $L^s$ bounds for $W$ for every $1<s<n/(n-2)$. Indeed the infimum on each fixed inner ball is bounded above by the logarithm estimate. Here and below we use the scalar local weak Harnack inequality for the Laplacian in smooth coordinates, e.g. \cite[Theorem 8.18]{GT}. Now $m\le WL\le C W$ by the maximum principle on $L$, and $1/A\le C W^4$ locally by the lower bounds on $d_\pm$. Thus the iteration of Section 6.1 starts with $K=1$ and $1+8\beta_0<s$. It proves a uniform positive lower bound for $A$ on compact sets.

On a sphere cutting off any end choose a small constant shift $\zeta$ such that $H^2-(V-\zeta)^2$ is uniformly positive both on that sphere and at the end, shifting the limiting price inward when necessary. This function is $A+2\zeta V-\zeta^2$, hence $c$-harmonic, so $H$ is uniformly bounded below all the way out the end. With $W\ge1$ and $L$ bounded above this gives two-sided bounds for $W,L,H,c$. The interior estimates, decay and compactness of Section 4.3 now give a solution at the limiting price. The same harmonic identity gives $A>0$ at finite points for any solution there. The calibrated identity (4.4) gives uniqueness. The kernel test in Section 4.4 requires only strict positivity of the multipliers at finite points, so local analytic dependence and the positive definite price derivative on differences persist.

\subsection{Corners and differentiability}

At any corner (4.3) gives $A=0$ identically. Since $H>0$, $V$ must have constant sign, excluding the mixed corners. At $\lambda=w$, put $P=\sum\sqrt{w_i}h_i$ and $T=\sum h_i/\sqrt{w_i}$. The unique solution is
\begin{equation*}
                  W=\sqrt{PT},\quad H=V=P/T,\quad L=WH .
\end{equation*}
Indeed $Y_+=d\log P$, $Y_-=d\log T$, giving electrovacuum and (4.1) by substitution. Conversely $V=H$ gives these logarithmic differentials for the factors $W\sqrt H$ and $W/\sqrt H$, which must therefore be harmonic with the indicated limits. Reverse $V,G$ at $\lambda=-w$. These are minimizing by the single-square identity of Section 5.1.

Shifting $V$ by a constant leaves all equations unchanged. Thus at a same-sign corner one can shift into the open box and use Section 4 for analyticity. At any price with a strict coordinate, the Fredholm and linearized argument of Section 4.4 applies directly. Invertibility there requires only positivity of $u_\pm$ at finite points since the kernel test sets their weighted sum of squares equal to zero. The coefficients still decay at the required rates because $H$ is globally bounded below for the solution in question. Hence the implicit function theorem gives a local analytic branch. For fixed weights, (4.5) gives positive definiteness in every nonconstant direction. The formula for $d_\lambda B$ extends from interior prices by this analyticity since on the box the branch computes $B$.

\subsection{The mixed corners have no finite supporting charge}

Fix a mixed corner $\lambda^*$ and put $P_\pm=\sum_{\lambda_i^*=\pm w_i}\sqrt{w_i}\,h_i$. Write $\mathcal E(f)=\int|df|^2$. Then
\begin{equation*}
               \tfrac{p\omega}{2} B(w,\lambda^*)=-\mathcal E(P_+)-\mathcal E(P_-).
\end{equation*}
The lower bound is the separate square completion of (6.4), including nonnegative weighted slacks for general competitors. Equality would require $Y_\pm=d\log P_\pm$, impossible since each $P_\pm$ tends to zero at some end whereas $Y_\pm$ is integrable along each ray. For sharpness take
\begin{equation*}
 P_{\pm,t}=P_\pm+t\sum_{\lambda_i^*=\mp w_i}h_i/\sqrt{w_i},\qquad
 W_t=\sqrt{P_{+,t}P_{-,t}/t},\quad G_t=\tfrac12 d\log(P_{+,t}/P_{-,t}) .
\end{equation*}
These are normalized electrovacuum for $t>0$. Their signed flux contributions at each end use only the factor whose original end value is positive there. Those logarithmic fluxes converge to the corresponding fluxes of $P_\pm$ divided by $\sqrt{w_i}$. Integration by parts gives precisely the asserted limit.

At prices $(1-s)\lambda^*$ the two harmonic tests for the lower bound are
\begin{equation*}
             b_\pm=\sqrt{1-s/2}\,P_\pm+\sqrt{s/2}\,P_\mp .
\end{equation*}
The cross energy $\int dP_+\cdot dP_-$ is strictly negative by the strictly negative off-diagonal entries of the end Dirichlet matrix (Section 2.2). Consequently
\begin{equation*}
 B(w,(1-s)\lambda^*)\ge B(w,\lambda^*)+c_3\sqrt{s}
\end{equation*}
for $0<s<1$ and some $c_3>0$. This gain dominates every finite linear loss of order $s$. The corner exclusion follows.

\section{Critical charge and the three-dimensional gap}

We first treat all dimensions $n\ge3$ and later isolate a phenomenon of dimension three.

\textbf{Theorem 7.1.} For unit weights and charges $Q=t(e_i-e_j)$ at distinct ends, $t\ge0$, the outcome depends on the presence of even one more end.

\par\smallskip\noindent $\bullet$\enspace With exactly two ends the infimum is attained uniquely at every strength.
\par\smallskip\noindent $\bullet$\enspace With at least three ends there is a finite $T>0$ depending on the reference and the pair. For $0\le t\le T$ the infimum is attained uniquely by smooth electrovacuum. For $t>T$ it is never attained and
\begin{equation*}
              I_{\mathbf1}(t(e_i-e_j))=
              I_{\mathbf1}(T(e_i-e_j))+2(t-T).                        \tag{7.1}
\end{equation*}
The value is continuously differentiable and is strictly convex and analytic up to the threshold from below, with strictly positive left second derivative there and zero right second derivative. Every greater mass sum occurs. The local convergence assertion for dimension three will be included in the proof of Theorem 7.3.

No symmetry or separation is required. For instance take Euclidean three-space punctured at two distinct points and multiply its metric by $(1+b_1/|x-x_1|+b_2/|x-x_2|)^4$ with $b_i>0$. Any pair of its three ends exhibits (7.1).

\subsection{A decomposition for all charges}

Let $\mathcal B=\prod_i[-w_i,w_i]$ for positive weights. Exclude only corners having both signs. For every remaining price let $(a(\lambda),q(\lambda))$ be the electrovacuum response of Section 6, including the specified source-free solution at $\lambda=\pm w$. Use the normal cone
\begin{equation*}
 N(\lambda)=\{r:r_i=0\ \text{if }|\lambda_i|<w_i,\quad
               r_i\lambda_i\ge0\ \text{otherwise}\}.
\end{equation*}

\textbf{Theorem 7.2.} For every charge vector $Q$ there is a decomposition
\begin{equation*}
 Q=q(\lambda)+r,\quad r\in N(\lambda),\qquad
 I_w(Q)=w\cdot a(\lambda)+\sum_i w_i|r_i|.                             \tag{7.2}
\end{equation*}
The response data and residual $r$ are unique. If $r=0$, the response is the unique minimizer. If $r\ne0$, attainment occurs exactly when every entry of $r$ is strictly positive or every entry is strictly negative. Each of those two cases admits many realizations.

\textbf{Proof.} Write $B=B(w,\cdot)$. It is finite and upper semicontinuous on the closed box since it is an infimum of affine functions bounded below by the separate harmonic squares in Section 6. By Section 4.5, the maximum of $B(\lambda)+\lambda\cdot Q$ is $I_w(Q)$. The maximum exists by compactness, and Section 6 excludes mixed corners. Differentiating in every feasible direction by Section 6 shows that maximality is equivalent to $Q-q(\lambda)\in N(\lambda)$ by concavity. This gives (7.2). If two maximizers differed by more than a constant vector, strict concavity along their segment by Section 6 would be violated. Constant shifts of $V$ preserve the solution fields. Thus the response and residual are unique.

Any realizing pair must minimize the free-charge functional at the maximizing price. With a strict coordinate Section 6 forces it to be the response itself. At $\lambda=\pm w$, Section 5.1 gives the two alternatives stated, by holding one harmonic factor fixed and allowing the other to be superharmonic. Zero residual forces both factors harmonic. For a strictly signed residual one can vary the locations of the realizing source bumps. Conversely strictly signed residuals require the corresponding same-sign corner. This proves Theorem 7.2.

\subsection{The threshold}

Take unit weights. Whenever the price is not constant, the charge at an end with maximum price is strictly positive and at one with minimum price strictly negative. In fact $V$ solves a scalar conductivity equation. Its flux vector is exactly $q$ with the normalization $\Phi$ applied to $c\,dV$. For fixed solution coefficients this is the Dirichlet matrix of the ends applied to $\lambda$. Off-diagonal entries are strictly negative. To see this, solve for the harmonic measures of $c$ by using the metric $c^{2/p}g_0$ whose Laplacian is $c^{-n/p}\operatorname{div}(c\,d\,\cdot)$. Since $c\to1$ this metric satisfies the end hypotheses used in Section 2.2 for the ordinary Laplacian, whose proof does not use scalar flatness. The monopole coefficient on every other end is strictly positive by the barrier there. Symmetry and row sums zero follow by integration by parts and the constant solution.

For $0\le s\le2$ fix $\lambda_i=s/2,\lambda_j=-s/2$ and maximize $B$ over the other prices in $[-1,1]$. Assume first there is at least one other end. A mixed corner cannot maximize even on this face. Indeed at $s=2$ such a corner has at least one free coordinate $k$. Move just $\lambda_k$ toward zero by $\epsilon$. In the square lower bound of Section 6.4 one test function changes by $O(\epsilon)h_k$ and the opposite one gains $\sqrt{\epsilon/2}\,h_k$. Its cross energy with the old opposite test is strictly negative. Thus $B$ increases by at least a positive multiple of $\sqrt{\epsilon}$ for small $\epsilon$, as in Section 6. No other $s$ permits a mixed corner.

Every free coordinate is interior. At a free endpoint of the interval the strict charge sign just proved makes the inward derivative of $B$ positive. Hence at the maximizing price $\lambda(s)$ all free charges vanish. Strict concavity with the two coordinates fixed gives uniqueness. The derivative matrix of free charges in free coordinates is positive definite by Section 6, so the implicit function theorem gives analytic dependence up to both endpoints. Indeed the local critical branch still has interior free coordinates and maximizes by concavity.

By flux conservation $q(\lambda(s))=t(s)(e_i-e_j)$ with $t(0)=0$. By Section 6,
\begin{equation*}
             t'(s)=\lambda'(s)\cdot Dq(\lambda(s))\lambda'(s)>0 .
\end{equation*}
Thus $T=t(2)>0$ is finite. Up to $T$ the inverse $s(t)$ gives zero residual. The mass value $B(\lambda(s(t)))+ts(t)$ has derivative $s(t)$ and second derivative $1/t'(s(t))$. Beyond $T$ keep $\lambda(2)$ and take residual $(t-T)(e_i-e_j)$. It belongs to the normal cone, giving (7.1) and nonattainment by Theorem 7.2. Greater values occur by Theorem 4.2. With just two ends a nonzero neutral residual needs a mixed corner, already excluded. This proves the attainment and value statements.

More generally take any nonzero neutral vector $v$ with at least one zero entry. Fix prices equal to $\operatorname{sign}(v_i)$ at all nonzero entries and maximize $B$ in the remaining coordinates. The same one-coordinate perturbation excludes mixed corners, and the same derivative test gives interior free prices with zero free charges. At this price $\lambda$ the response charges have the strict signs of $v$ on its support. Hence for
\begin{equation*}
                     t>\max_{v_i\ne0} q_i(\lambda)/v_i
\end{equation*}
the value at $tv$ is exactly $B(\lambda)+t\sum|v_i|$ and is unattained. The strict inequality here concerns the final linear interval and need not describe the first loss of attainment in a general direction.

\subsection{A strict gap in dimension three}

We now specialize to $n=3$, so $p\omega/2=2\pi$.

\textbf{Theorem 7.3.} At any neutral $Q$ with nonzero residual in (7.2) the infimum over divergence-free fields is strictly greater than $I_w(Q)$, even allowing arbitrary scalar curvature surplus. The same strict gap holds if the source must be supported in any fixed compact set. In particular these gaps hold past the threshold in (7.1).

Let an admissible sequence with charges $Q$ have $w\cdot a$ tending to $I_w(Q)$. Denote the response at its maximizing price by stars. This price has a strict coordinate since a nonzero neutral residual has both signs. Then
\begin{equation*}
 \log W\to\log W_* \text{ in } H^1_{\rm loc},\qquad
 G\to G_* \text{ in } L^2_{\rm loc}.
\end{equation*}
There is also a precise description of energy loss. Put $X=d\log W$, $Y_\pm=X\pm G$, $s_\pm=-\operatorname{div}Y_\pm-|Y_\pm|^2$. As measures on the compact space obtained by adding one point for each end,
\begin{equation*}
 (s_\pm+|Y_\pm-Y_{\pm,*}|^2)\,dV_0
                 \ \rightharpoonup\ 2\pi\sum_i (|r_i|\mp r_i)\delta_i.       \tag{7.3}
\end{equation*}

\textbf{Proof.} By (4.4), the integrals of these nonnegative densities against $u_\pm$ of Section 6 sum to $2\pi$ times the weighted mass excess. This gives the strong local gradient statements by strict positivity on compact sets. Also $\int (|X|^2+|G|^2)\le2\pi\sum a_i$ by integrating the half sum of the slack equations. This is uniformly bounded since each increment is nonnegative and the weights positive. Thus the measures have bounded masses as well. On the strict end the two $u_\pm$ are bounded below on a whole tail, so the gradients converge strongly there. The zero limiting difference of the logarithms at that end and the radial argument of Section 6.2 then give convergence in $L^2$ on a fixed annulus, hence on all compact sets by Poincaré.

Take a subsequence on which $a$ and both measures converge, with limiting increments $\bar a$. All measure limits are supported on the added points. To obtain the mass at $i$, test with a smooth function equal to one near that infinity and zero near the others. Indeed the densities equal
\begin{equation*}
 -\operatorname{div}(Y_\pm-Y_{\pm,*})
           -2Y_{\pm,*}\cdot(Y_\pm-Y_{\pm,*}).
\end{equation*}
The last term tends weakly to zero against bounded tests by the uniform global $L^2$ bound and local convergence, since $Y_{\pm,*}\in L^2$. In the divergence term only the end flux survives. The limiting mass there is $2\pi(\bar a_i-a_i^*\mp r_i)$. Thus $\bar a_i-a_i^*\ge|r_i|$, and equality holds at every end by (7.2) and positive weights. This proves (7.3) and convergence of the whole mass vector without taking subsequences.

Finally suppose the sources along a minimizing sequence were supported in a common compact set. Take an annulus in an end with $r_i\ne0$ beyond that set. By strong convergence, on a subsequence and almost every fixed coordinate sphere there we have $H^1$ convergence of logarithms on the sphere and $L^2$ convergence of the electric one-forms. This follows by integration in radius and extracting a subsequence with summable squared errors. By Onofri~\cite{Onofri} on the coordinate sphere with the unit round measure the exponentials $W^2$ converge in $L^2$ there, since the logarithms converge in measure and their exponentials are uniformly bounded in every finite power. Thus the flux of $W^2G$ through such a sphere converges to that of the response. But these fluxes divided by $2\pi$ equal $Q_i$ and $q_i$ respectively by the divergence theorem, impossible. Hence the strict gap. There are divergence-free competitors at every neutral charge by Section 2.2, so the divergence-free infimum is finite.

\section{All rays of unbounded attainment}

Use equal weights and abbreviate $I=I_{\mathbf1}$. For a nonzero direction $v$, call the ray exceptional if the minimum at $tv$ is attained for arbitrarily large $t$. In this section all directions have coordinate sum zero.

\textbf{Theorem 8.1.} For unit weights, among nonzero neutral rays $t v$ ($\sum v_i=0$, $t>0$) exactly $2^l-2$ oriented rays admit minimizers for arbitrarily large strengths, in every dimension. They admit minimizers at every strength. For $v$ of full support write
\begin{equation*}
 \begin{gathered}\sigma_i=\operatorname{sign}v_i,\quad c_{ij}=-\Phi_i(dh_j)\ (i\ne j),\\
 C_i=\sum_{\sigma_j\ne\sigma_i}c_{ij},\quad C=\tfrac12\sum C_i,\\
 b_i=\sigma_i C_i,\quad \rho=\min_i |v_i|/C_i .\end{gathered}
\end{equation*}
where $h_j$ are the reference harmonic measures of the ends. The exceptional rays are precisely those spanned positively by the $b$ for nontrivial cuts. With $q(t)$ denoting the charge vector of the response in Theorem 7.2, the response and value satisfy
\begin{equation*}
 q(t)=\rho t b+o(t),\qquad
 I(tv)=t\|v\|_1-4C+\frac{4C}{\rho t}+o(t^{-1}).                        \tag{8.1}
\end{equation*}

\subsection{Near a mixed corner}

Let $v$ have full support. Write $P_\pm=\sum_{\sigma_i=\pm1} h_i$ and put
\begin{equation*}
               \mathcal D(a,q)=\sum_i(a_i-\sigma_i q_i)+4C .
\end{equation*}
The harmonic squares give for electrovacuum
\begin{equation*}
 \sum_\pm\int P_\pm^2 |Y_\pm-d\log P_\pm|^2
                            = (p\omega/2)\mathcal D(a,q).             \tag{8.2}
\end{equation*}
Indeed $\int |dP_\pm|^2=p\omega C$. For the response of Theorem 7.2 to $tv$ we have
\begin{equation*}
 0\le\mathcal D(a^*,q)=I(tv)-t\|v\|_1+4C\le 4C/h,\qquad
                         h-h^{-1}=\rho t,\quad h>1.                 \tag{8.3}
\end{equation*}
For the equality, (7.2) and the flux signs give $0\le\sigma_i q_i\le t|v_i|$, with equality on the right for at least one index since a mixed corner is excluded and same-sign corners have $q=0$. For the upper bound take the harmonic-pair electrovacuum of labels $\sigma_i(\log h)/2$ in Section 2.2. Its charges are $(h-h^{-1})b$ and its increments $(h+h^{-1}-2)C_i$. Apply the unit slope bound of Section 4.5 to the residuals to give (8.3). This also proves that the maximizing prices tend to the mixed corner $\sigma$ since $B\le0$ by the trivial competitor and $\lambda\cdot v$ has a unique maximizer. In particular for large $t$ the responses have some strict coordinate and each $d_\pm=\sqrt{u_\pm}$ has positive uniform lower bounds on compact sets by harmonic interpolation from its own side.

Equation (8.2) gives on compact sets
\begin{equation*}
 G\to G_*=\tfrac12 d\log(P_+/P_-)\quad\text{in }L^2,\qquad
 \log(W/K)\to\tfrac12\log(P_+P_-)\quad\text{in }H^1                   \tag{8.4}
\end{equation*}
for spatial constants $K=K(t)>0$. Take $\log K$ to be the mean difference of the logarithms on one fixed compact ball and apply Poincaré on larger connected domains. We must pass to the flux with the factor $(W/K)^2$. For general fields (8.4) alone would not justify this.

\subsection{Local integrability of the multipliers}

For either $u=u_\pm$ and $Y=Y_\pm$, we claim that $u$ is bounded in some $L^{1+\epsilon}_{\rm loc}$ uniformly in large $t$. First $d_\pm=\sqrt u$ has bounded local $L^1$ norm. Indeed $\int u|Y|^2$ is bounded by (6.3), and $\int |Y|^2$ on any fixed open ball has a positive lower bound for large $t$ by (8.2) and nonconstancy of $P_\pm$ there (unique continuation for harmonic functions). Hence the infimum of $\sqrt u$ on the ball is bounded above. Apply weak Harnack to (6.1).

Fix $1/2<\alpha<1$ with $\alpha\chi>1$. From $\operatorname{div}(du-2uY)=0$, testing by $\eta^2 u^{\alpha-1}$ and applying Young's inequality gives
\begin{equation*}
 \int|d(\eta u^{\alpha/2})|^2
      \le C_\alpha\int u^\alpha(|d\eta|^2+\eta^2|Y|^2).
\end{equation*}
For details of the test, let $D_0=\int\eta^2u^{\alpha-2}|du|^2$, $D_1=\int u^\alpha|d\eta|^2$ and $D_2=\int\eta^2u^\alpha |Y|^2$. Expanding the divergence identity before discarding any terms yields
\begin{equation*}
 (1-\alpha)D_0\le 2\sqrt{D_0D_1}
  +2(1-\alpha)\sqrt{D_0D_2}+4\sqrt{D_1D_2}.
\end{equation*}
Absorb the two terms containing $\sqrt{D_0}$ and differentiate the product to obtain the stated estimate. For the last term use the positive local lower bound on $u$ and (6.3). Sobolev on nested coordinate balls of radii $r<s$ in a fixed compact chart gives, with $f=u^{\alpha/2}$,
\begin{equation*}
       \|f\|_{2\chi,B_r}^2\le C(1+(s-r)^{-2}\|f\|_{2,B_s}^2).
\end{equation*}
Interpolate the last norm between $1/\alpha$ (bounded since $\int\sqrt u$ is bounded) and $2\chi$. By Young the right side is at most $\theta\|f\|_{2\chi,B_s}^2+C_\theta(1+(s-r)^{-k})$ for a finite $k$ independent of $\theta$. Iterating toward a fixed larger ball with gaps halving and $\theta<2^{-k-1}$ proves the uniform interior bound, since each individual solution is smooth on the larger closed ball. This proves the claim and hence a local $L^{1+\epsilon}$ bound on $m$.

\subsection{Passing the conserved flux}

The function $W/K$ is positive superharmonic and has bounded local first moment by weak Harnack and (8.4). Now
\begin{equation*}
       z=(K^4 A)^{-1}\le C_{\rm loc}(W/K)^4.
\end{equation*}
By Hölder and the bound on $m$, the starting integral in Section 6.1 is bounded for sufficiently small $\beta_0>0$. More explicitly let $r_0=1+\epsilon$ be the local exponent just obtained, and choose $8\beta_0 r_0/(r_0-1)\le1$. Then
\begin{equation*}
  \int m z^{2\beta_0}\le C\|m\|_{r_0}
    \left(\int(1+W/K)\right)^{(r_0-1)/r_0}
\end{equation*}
on the chosen ball. Here $K$ is a spatial constant, so the logarithmic divergence identity of Section 6.1 is unaffected. The resulting local bound on $z$ gives
\begin{equation*}
       (W/K)^2=2\sqrt{z u_+u_-}\le C_{\rm loc}m .
\end{equation*}
Here we used (6.2) and the local lower bounds to compare $u_+,u_-$ to $m$. Since $\int m |G|^2$ is uniformly bounded by (6.3), the forms $(W/K)^2G$ are uniformly integrable on compact sets by Cauchy--Schwarz and the $L^{1+\epsilon}$ bound on $m$. By (8.4),
\begin{equation*}
                   2(W/K)^2G\longrightarrow dP_+
                               \quad\text{in }L^1_{\rm loc}.
\end{equation*}
Both forms are divergence free, so testing against differentials of smooth functions equal to one near one end and zero near the rest gives $q/K^2\to b$.

From the inequalities and the equality at some index stated after (8.3) we obtain $K^2/t\to\rho$. This proves the response formula in (8.1). To see the value expansion, repeat the square bound with tests $P_\pm+sP_\mp$. The energies gain a factor $(1-s)^2$ and the opposite end weights are $s^2$, whence
\begin{equation*}
            \mathcal D(a^*,q)\ge8Cs-4Cs^2-s^2\sum_i(a_i^*+\sigma_i q_i).
\end{equation*}
The sum is $4\rho t C+o(t)$ by (8.3) and the response formula. Taking $s=1/(\rho t)$ gives the matching lower bound to (8.3). If $v\ne\rho b$, (8.1) forces nonzero residual at all sufficiently large strengths, which precludes attainment by neutrality. On the cut rays the two-level solution used in (8.3) minimizes for every strength by Theorem 2.1. Together with the zero-component case in Section 7.2 this proves Theorem 8.1.

The flux argument in this section applies to \textbf{calibrated responses}. The multiplier equations are essential. In particular there is no conflict with the concentrating divergence-free fields of Section 9.

\section{Exact realization without sources}

Keep the normalized conformal class of Section 2. Put $p=n-2$, $\omega=|\mathbb S^{n-1}|$ and $k=2/(p\omega)$. All differential operations and integrals without a subscript use the reference metric $g_0$. In terms of a vector field $F=W^2G$ (identifying forms and vectors), we have
\begin{equation*}
  g=W^{4/p}g_0,\qquad E^\flat_g=2W^{-2} F^\flat/p,\qquad
  a_i=-k\int_{\infty_i}\partial_\nu W,\qquad
  Q_i=k\int_{\infty_i} F\cdot\nu ,
\end{equation*}
with limiting outward fluxes. By the transformation in Section 2, the charged scalar curvature condition
$R_g\ge(n-1)p|E|_g^2+2(n-1)|\operatorname{div}_g E|$
of McCormick~\cite{McC} is equivalent to
\begin{equation*}
              -\Delta W\ge W^{-3}|F|^2+W^{-1}|\operatorname{div}F| .
\end{equation*}
We call this the sourced class. Electrovacuum means
\begin{equation*}
                  \operatorname{div} F=0,\qquad
                  -\Delta W=W^{-3}|F|^2 .                             \tag{9.1}
\end{equation*}
This is a time-symmetric initial constraint, without any staticity or curl condition.

\textbf{Theorem 9.1.} Suppose $n\ge4$. For each $Q$ with $\sum_i Q_i=0$ the set of \textbf{actual} mass vectors in the sourced class coincides with the set of actual mass vectors in smooth electrovacuum. Every end mass and charge is preserved simultaneously. This is an existence assertion for end data. We impose no approximation requirement for prescribed interior fields.

Consequently the electrovacuum mass range at fixed neutral charge is convex. Every positively weighted mass infimum agrees in the two classes, with exactly the same attainment alternatives. In particular beyond the critical charge of a neutral pair on a bridge with a third end, the divergence-free gap in dimension three disappears in every dimension at least four. For the strict three-dimensional inequality see Theorem 7.3. Thus the dimension restriction for universal realization cannot be lowered.

We first show how to add neutral residual charges to a minimizing response, with the sharp cost at infinity. In the interior of the mass range we then replace scalar curvature surplus by oscillating divergence-free fields and use a finite-dimensional argument to hit the data exactly.

\subsection{Scalar facts}

Write $\mathcal G f$ for the solution of $-\Delta u=f$ with zero end limits. For smooth compactly supported nonnegative $f$ this is positive unless $f=0$, and its end fluxes satisfy
\begin{equation*}
             -k\int_{\infty_i}\partial_\nu u=k\int h_i f ,
\end{equation*}
where $h_i$ are the reference harmonic measures. We use the inverse, expansion and barriers of Section 2.2. These also apply to smooth $O_{0,\gamma}(r^{-2n+2})$ right sides. We recall two local facts about the positive Green kernel. On compact sets it has a lower bound by a positive multiple of distance to the power $2-n$ near the diagonal, and it is symmetric. These follow from the local fundamental solution estimate and the Dirichlet exhaustion construction. To see finiteness in this setting, cut off a local Dirichlet Green function around the pole and correct the smooth compact error by $\mathcal G$. The resulting fundamental solution tends to zero at infinity and is positive by the maximum principle. Comparison on outer boundaries shows convergence from the exhaustion, giving symmetry. We use classical scalar elliptic estimates, as in \cite[Chapters 4, 6 and 8]{GT}.

For a smooth $O_{1,\gamma}(r^{1-n})$ field $F$, the equation $-\Delta U=|F|^2 U^{-3}$ with limits one has a unique positive solution and
\begin{equation*}
                       1\le U\le1+\mathcal G(|F|^2).
\end{equation*}
Indeed these are ordered sub- and supersolutions. On smooth truncations with boundary value one iterate after adding a sufficiently large positive constant times $U$ to both sides of the equation, making the new right hand side increasing on the interval. Interior estimates and exhaustion give a solution, uniqueness follows by the maximum principle, and rescaled estimates followed by the expansion give the required falloff. The same comparison puts $U$ below every positive supersolution tending to one. If two such functions are ordered, their ADM increments are ordered at each end by the monopole coefficients whenever their Laplacians have the improved decay above.

\subsection{Transport on a thin tube}

Choose finitely many distinct marked points inside a single tube chart around a compact embedded smooth arc, at coordinates $(s_i,0)$ with room beyond the first and last points. Such an arc through a finite ordered list exists by joining paths, smoothing and perturbing relative to the marked points to remove intersections in dimension at least three. Use a smaller compact cylinder inside the chart. Constants here may depend on the chart.

Take a nonnegative smooth radial mollifier of integral one supported in the Euclidean unit ball in dimension $n$. Use $N$ scales $r_j=r_1 2^{1-j}$ with $r_1<1$ small. At each point let $\psi_i$ be the probability density relative to reference volume given by the average of the $N$ Euclidean mollifiers at these scales centered there. For bounded coefficients $\alpha_i$ of sum zero one can find a smooth compactly supported field $Z$ with $\operatorname{div}Z=-\sum_i\alpha_i\psi_i$ and a smooth $U\ge0$ tending to zero with
\begin{equation*}
 -\Delta U\ge0,\quad \int(-\Delta U)\le C\epsilon,\quad
              \int |Z|^2/(1+U)^3\le C\epsilon^{-3}/N.                 \tag{9.2}
\end{equation*}
Here $N$ counts scales, independently of the earlier abbreviation for $n-1$. We use $0<\epsilon<1$ and the constants are independent of $N$ and sufficiently small $r_1$.

Write $J$ for the chart volume density. With $y$ transverse and $s$ longitudinal take $JZ$ to be the longitudinal Euclidean field obtained by integrating $-J\sum_i\alpha_i\psi_i$ from the left to $s$ along each line. Beyond the last bump this is zero by common transverse marginals and zero sum. The portion at scale $r_j$ has size at most $C r_j^{1-n}/N$ and vanishes for $|y|\ge r_j$. Thus on each shell $r_{j+1}<|y|\le r_j$, and on the last core $|y|\le r_N$, the total size is at most $C r_j^{1-n}/N$, using $j=N$ in the core.

Take $U$ to be the Green potential of a smooth tube density of size $\epsilon r_N^{1-n}$ supported where $|y|\le 2r_N$ on a slightly longer interval, equal to that size for $|y|\le r_N$ throughout the needed interval with a margin. Its total mass is at most $C\epsilon$. At a point in the indicated shell or core where $Z$ may be nonzero, integrate over a longitudinal segment of length $r_j$ and transverse radius $r_N$. The Green bound gives $U\ge c_0\epsilon r_j^{3-n}$. Thus each shell and the core contribute at most
\begin{equation*}
 C\epsilon^{-3}N^{-2} r_j^{n-1+2(1-n)+3(n-3)}
             = C\epsilon^{-3}N^{-2} r_j^{2n-8}
\end{equation*}
to the last integral of (9.2). Summation proves the claim. In dimension four the exponent vanishes, so spreading the current over many scales matters.

\subsection{Adding a neutral residual at infinity}

Start with any smooth electrovacuum $(W_0,F_0)$ of charge $q$ and mass increment $a^0$. For any vector $r$ with sum zero we construct smooth electrovacua at charge $q+r$ with increments at most
\begin{equation*}
                            a_i^0+|r_i|+o(1)                          \tag{9.3}
\end{equation*}
at every end simultaneously. Only an upper estimate is asserted at this step.

Put one marked point far out each end. Choose the support balls from Section 9.2 small enough to lie in their assigned tails. Let $H_{ij}=\int h_i\psi_j$ with $h_i$ the harmonic end measures. As the points recede this matrix tends uniformly to the identity for all such $N$, choosing the supports in successively farther tails. Hence we can choose $\alpha$ with $kH\alpha=r$. The coefficients remain bounded and sum to zero since the columns sum to one. Although the constants in (9.2) depend on the chosen path, for each fixed configuration choose $\epsilon$ small and then $N$ large enough that both errors in (9.2) tend to zero along the sequence. The coefficient bound used in (9.2) holds before making these choices.

Put
\begin{equation*}
 f_j=\mathcal G(|\alpha_j|\psi_j),\quad
 V_j=\sqrt{1+2 f_j},\quad F_j=-\operatorname{sign}(\alpha_j)\,df_j .
\end{equation*}
Use zero sign at zero. Then $\operatorname{div}F_j=\alpha_j\psi_j$ and
\begin{equation*}
 -\Delta V_j=|\alpha_j|\psi_j/V_j+|F_j|^2/V_j^3,\qquad
                  \int |F_j|^2/V_j^3\le |\alpha_j|.
\end{equation*}
The last statement uses integration and the unchanged leading flux from $f_j$. Therefore
\begin{equation*}
  F=F_0+\sum_j F_j+Z,\qquad V=W_0+\sum_j(V_j-1)+U
\end{equation*}
give divergence zero and exactly the required charge for $F$, and the desired upper estimate for the mass increments of $V$, since $kH|\alpha|\to |r|$ componentwise. All factors tending to one are at least one.

We check that $\int (|F|^2/V^3+\Delta V)_+\to0$. In addition to the separate diagonal estimates it suffices to bound cross terms. The weighted fields $F_j/V_j^{3/2}$ have bounded $L^2$ norms and their squared integrals outside any fixed tail of their own end tend to zero. Indeed $f_j$ tends uniformly to zero on compact sets by symmetry of the Green kernel and uniform decay at infinity for poles in a fixed compact set. For the latter, bound the kernel uniformly on an enclosing sphere by compactness off the diagonal and compare with a decaying radial barrier on that end. The gradient also tends to zero on fixed compact sets by harmonic estimates. On each other end outside a fixed sphere the Dirichlet integral of $f_j$ goes to zero by integration by parts, using decay at infinity and the small sphere values and derivatives. Thus the cross integrals between different $j$ tend to zero by Cauchy--Schwarz on disjoint tails and their complement, and likewise for the fixed $F_0/W_0^{3/2}$. The contribution of $Z/V^{3/2}$ tends to zero in $L^2$ by (9.2). More precisely, each mixed product divided by $V^3$ is bounded by the product of the two corresponding separately weighted fields since $V$ dominates both denominators before taking powers. For two moving indices split the integral into one fixed tail and its complement. On each piece one factor tends to zero in $L^2$ and the other stays bounded. For a moving index and the fixed field take the tail first so far out that the fixed field has arbitrarily small norm there. This proves the positive-part estimate without requiring any pointwise convergence in a moving tube.

Add to $V$ the Green potential of a smooth nonnegative majorant of that positive part with integral still tending to zero and $O_{0,\gamma}(r^{-2n+2})$ tail. For example smooth the positive part of the signed error $e$ by $(e+\sqrt{e^2+\delta^2 b^2})/2$ using a fixed smooth positive weight $b$ with that decay, and take $\delta\downarrow0$. This makes a supersolution for (9.1) because increasing $V$ decreases the required right hand side. Its added mass tends to zero by Section 9.1. The exact solution below it proves (9.3).

For fixed neutral $Q$ and positive weights use Theorem 7.2 to choose the response of charge $q$ and residual $r$ in (7.2). Since $q$ is neutral, so is $r$. By (9.3) the weighted infimum over electrovacua equals the sourced infimum. We next turn this equality of infima into exact vector realization.

\subsection{Filling every strict upper orthant}

Fix one electrovacuum $(W_0,F_0)$. For any prescribed positive increases $t_i>0$ we can realize exactly $a^0+t$ in electrovacuum, with unchanged end charges.

First take a small closed ball of parameters $s$ about $t$ inside the positive orthant. Choose unit nonnegative bumps sufficiently far out the ends for their harmonic moment matrix to be so close to the identity that its inverse takes the entire ball into the positive orthant. Linear combinations with positive coefficients therefore give smooth nonnegative compactly supported densities $\mu_s$ depending continuously on $s$ with $k\int h_i\mu_s=s_i$. Put
\begin{equation*}
         W_s=W_0+\mathcal G\mu_s,\qquad
         D_s=-\Delta W_s-|F_0|^2/W_s^3\ge0.
\end{equation*}
Their increments are $a^0+s$. The $D_s$ have uniformly integrable tails by the bound by $|F_0|^2$ outside a compact set.

For arbitrarily small $\delta>0$ we construct smooth compactly supported divergence-free fields $Z_s$, with support in a common compact set and continuous in $s$ in smooth norms, such that uniformly
\begin{equation*}
       \int\left|-\Delta W_s-|F_0+Z_s|^2/W_s^3\right|<\delta.           \tag{9.4}
\end{equation*}
First restrict to a compact region with small tail error. Cover up to arbitrarily small volume by finitely many disjoint small coordinate cubes, using a finite atlas, successive subdivisions in the open parts remaining after previous closed cubes and volume regularity. Work inside slightly larger fixed charts with controlled coordinates. On each cube freeze the metric, volume density $J$, field $F_0$ and the scalar $A_s=(W_s^3D_s)^{1/2}$ at its center. The errors in these approximations are uniformly small by continuity on compact sets. Choose a constant vector $e$ of frozen norm one perpendicular to the frozen field. Choose a constant nonzero covector $\xi$ annihilating $e$, and a constant antisymmetric array $B^{ab}$ with $B^{ab}\xi_b=e^a$. In linear coordinates normalized at the center these choices can have bounded size.

Use a smooth cutoff $\zeta$ supported inside the cube, one except on a thin boundary layer. Let $b$ be smooth periodic of mean zero, $|b|\le1$, equal to $1$ or $-1$ except on an arbitrarily small fraction of each period (smooth the symmetric square wave). Let $P$ be a bounded periodic primitive. With subscript $0$ denoting frozen values, set on this cube
\begin{equation*}
         J Z_s^a=J_0 A_{s,0}\,\partial_b
             \left(B^{ab}\zeta\,P(L\,\xi\cdot x)/L\right)
\end{equation*}
with summed coordinate index $b$. This has exactly zero divergence. The leading term after division by $J$ is $(J_0/J)A_{s,0}\zeta\, b(L\xi\cdot x)e$, with uniform error tending to zero as $L\to\infty$. By slicing parallel to a direction on which $\xi$ is nonzero, the exceptional fraction in the cube tends to the exceptional fraction of one period. Where $\zeta=1$ and $b=\pm1$, orthogonality gives the desired squared norm $|F_0|^2+W_s^3D_s$ up to the freezing and derivative errors. All terms are uniformly bounded after choosing $L$ sufficiently large. Choosing successively the tail, omitted volumes, mesh, transition fractions and derivative errors small proves (9.4). Only the frozen amplitudes depend on the parameter.

Let $U_s$ be the exact solution of (9.1) for $F_0+Z_s$. Then $v=U_s-W_s$ solves $(-\Delta+P_s)v=e_s$ with $P_s\ge0$ by monotonicity of the inverse cube and $\|e_s\|_1<\delta$. Comparison gives $|v|\le\mathcal G |e_s|$ by the maximum principle (or use the smooth majorant above). Thus the individual mass errors are at most $k\delta$. The mass increments $A(s)$ of the exact solution vary continuously. Indeed the same comparison for two parameters bounds each difference by $k$ times the $L^1$ norm of the difference of the squared field norms, since the solutions are at least one and the fields coincide outside the cubes. Take $\sqrt l\,k\delta$ smaller than the ball radius. The map $s\mapsto s+a^0+t-A(s)$ maps the ball into itself and has a fixed point by Brouwer, proving exact prescription.

\subsection{Closing the range}

Let $\mathcal R$ be the joint sourced range of mass increments and charges. It is convex with nonempty interior by Sections 4.2 and 4.5. Any realized boundary point with neutral charge already has electrovacuum data by Theorem 5.1. Indeed on the single harmonic faces neutrality forces the superharmonic residual to vanish. The other cases are electrovacuum by that theorem.

Suppose $(a,Q)$ is interior and $Q$ neutral. Let $K$ be the closure of the sourced mass range at these fixed charges. It lies in the nonnegative orthant by superharmonicity and contains a point strictly below $a$ in every coordinate. Minimize
\begin{equation*}
                        -\sum_i\log(a_i-x_i)
\end{equation*}
over $x\in K$ with $x_i<a_i$. A minimizer exists by boundedness and divergence at the upper faces. Taking directional derivatives toward any point of $K$ shows this $x$ minimizes $w\cdot x$ with $w_i=1/(a_i-x_i)>0$.

For this $w$ take a price and response from (7.2). In fact $x=a^*+|r|$ componentwise. To see this vary each weight to $w_i'=w_i(1+\theta_i)$ and the corresponding price to $\lambda_i'=\lambda_i(1+\theta_i)$ for small independent real $\theta_i$. Then
\begin{equation*}
          w'\cdot x-\lambda'\cdot Q\ge B(w',\lambda')
\end{equation*}
by closure, with equality at zero. The derivative on the right is given by the original minimizing response held fixed. Indeed the original and perturbed minimizers give opposite bounds for the difference by evaluating their respective linear functionals of the parameter increment, and the responses vary continuously by Section 6.3. Thus
\begin{equation*}
             w_i(x_i-a_i^*)=\lambda_i(Q_i-q_i)=w_i|r_i|.
\end{equation*}
This works even at a same-sign corner.

By (9.3) applied to this response, some electrovacuum with charges $Q$ has all its increments strictly below $a$. Section 9.4 increases them exactly to $a$ while keeping $Q$. This proves Theorem 9.1. In particular the supporting price has served two different purposes. For the scalar infimum one needs only the scalar comparison coming from its value. To obtain a realization at a given interior point one uses all the supporting equalities under independent changes in the weights. These equalities identify the individual upper bounds in (9.3) with an interior slack of the prescribed vector.

\section{Localization of signed charge}

Use the geometric assumptions, notation and sourced inequality of Section 9, with $n\ge4$. Let $(a,Q)$ be \textbf{any realized} vector of mass increments and end charges in that class. The normalized charge measure is
\begin{equation*}
              d\nu=k\operatorname{div}F\,dV_0
                  =\omega^{-1}\operatorname{div}_g E\,dV_g .
\end{equation*}
Its total is $\sum_i Q_i$. Prescribe finitely many pairwise disjoint nonempty open sets $U_j$ and nonzero real numbers $c_j$ with $\sum_j c_j=\sum_i Q_i$. Allow the empty list for zero total. Ask for a smooth realization with equality in the curvature inequality and
\begin{equation*}
                \nu=\sum_j c_j \nu_j,\qquad
 \nu_j\ \text{a smooth probability density compactly supported in }U_j .
\end{equation*}

\textbf{Theorem 10.1.} For interior points of the joint range every prescription works. In particular opposite charges of arbitrarily large magnitude can be placed in arbitrarily small disjoint balls without changing a single asymptotic mass or end charge.

For boundary points of zero total charge only the empty list works. For the other boundary points use the representation of Theorem 5.1, case 1,
\begin{equation*}
           (a,Q)=(a^\theta+t,q^\theta+\epsilon t),\qquad
 t_i>0,\qquad \theta_i=(\epsilon/2)\log w_i,\qquad \epsilon\in\{1,-1\}.
\end{equation*}
Write
\begin{equation*}
 A=\sum_i\sqrt{w_i}h_i,\qquad b_i=\sqrt{w_i}h_i/A .
\end{equation*}
Then the exact criterion is
\begin{equation*}
  \operatorname{sign}c_j=\epsilon\quad\text{for all }j,\qquad
           t\in\sum_j |c_j|\operatorname{ri}\operatorname{conv} b(U_j).       \tag{10.1}
\end{equation*}
Here the sum is Minkowski addition and the relative interiors are in the hyperplane of coordinate sum one. The boundary criterion holds also in dimension three.

One consequence is that the \textbf{entire} sourced range in $n\ge4$ is already realized with equality in the scalar bound and charge density of one sign, allowing zero. Another is that at any fixed interior point the smooth charge measures of equality data are weakly dense among all finite signed Radon measures with the correct total. Indeed approximate the positive and negative parts by finitely many point masses preserving each total, moving atoms slightly to make positions distinct. This can be done by fine finite partitions on increasing compact sets with the mass of each remaining tail placed at a point. Use the theorem with disjoint balls of radii tending uniformly to zero. Tightness of the total variations and uniform continuity on compact sets give convergence against bounded continuous functions.

\subsection{Interior placement}

The proof replaces the neutral transport in Section 9.3 by a current with additional endpoints. We give the changes in detail since placing charge in a fixed compact region could otherwise cost a positive amount of mass.

Fix any smooth electrovacuum response $(W_0,F_0)$ and any desired change $r$ in its end charges, so $\sum r_i=\sum c_j$. As in Section 9 choose one remote point per end and also one point of each $U_j$ in a fixed compact set, all distinct. Use one tube as there and identical averaged mollifiers in tube coordinates, denoted by $\psi_i$ at the remote points and $\chi_j$ in the prescribed sets, as densities relative to $dV_0$. Make the initial scale small enough for all support conditions. With $H_{di}=\int h_d\psi_i$ take $kH\alpha=r$. Thus $\sum_i\alpha_i=\sum_j c_j/k$. Apply Section 9.2 to obtain
\begin{equation*}
       \operatorname{div}Z=-\sum_i\alpha_i\psi_i+\sum_j(c_j/k)\chi_j
\end{equation*}
and a positive potential $U$ with the bounds (9.2) there. The constants are uniform in the outer scale $r_1$ once the arc is fixed and $r_1$ sufficiently small. The coefficients are bounded independently of scale and of the number of mollifiers as the remote points recede.

There is one extra estimate. Throughout every prescribed bump the tube lower bound in that proof gives
\begin{equation*}
                          U\ge C_{\rm arc}\varepsilon r_1^{3-n}
\end{equation*}
with $C_{\rm arc}>0$. This follows by integrating the tube density over a segment of length $r_1$ even when $Z$ vanishes at the point. After fixing the arc, take the tube mass parameter $\varepsilon$ small, then $r_1$ so small that this lower bound is arbitrarily large, then the number of scales so large that the weighted energy in (9.2) is arbitrarily small. These choices are possible separately along each member of the sequence of receding remote points.

Use the remote potentials and fields of Section 9.3 unchanged, forming $V$ and $F$ there. Then
\begin{equation*}
         \operatorname{div}F=\sum_j(c_j/k)\chi_j,\qquad
               \int |\operatorname{div}F|/V=o(1).
\end{equation*}
The absolute value is smooth by disjoint supports. The cross estimates in Section 9 still apply since the added endpoints affect only the tube. In particular the field has exactly the desired end fluxes, and
\begin{equation*}
       \int \left(\Delta V+|F|^2/V^3+|\operatorname{div}F|/V\right)_+=o(1).
\end{equation*}
The majorant and comparison argument of Section 9 applies to the decreasing right side
\begin{equation*}
               -\Delta W=|F|^2/W^3+|\operatorname{div}F|/W .                \tag{10.2}
\end{equation*}
Indeed one and $1+\mathcal G(|F|^2+|\operatorname{div}F|)$ are ordered barriers with the same asymptotics as before. Thus we have smooth equality data with the prescribed charge distribution among the sets and mass increments at most $a_i^0+|r_i|+o(1)$.

Now take an interior $(a,Q)$. The logarithmic minimization and price variation in Section 9.5 use no neutrality assumption. They give a response with increments $a^0$, charges $q$ and $r=Q-q$ such that $a^0+|r|<a$ coordinatewise. The preceding construction therefore realizes the charges with all increments strictly below the targets.

Finally apply the filling argument of Section 9.4 starting at these new data $(W_*,F_*)$. The defect used for the amplitudes is now
\begin{equation*}
        D_s=-\Delta W_s-|F_*|^2/W_s^3-|\operatorname{div}F_*|/W_s,
       \qquad W_s=W_*+\mathcal G\mu_s.
\end{equation*}
It is nonnegative by monotonicity and has the same tail control. The local oscillations are divergence free, so exactly the same squared-norm approximation gives the small residual for (10.2). In the scalar difference equation the new term only adds the nonnegative coefficient $|\operatorname{div}F_*|/(U_sW_s)$ for the exact solution $U_s$. It cancels at fixed scalar argument when comparing parameters. Thus the mass estimates and fixed point argument are unchanged, and the charge measure is preserved exactly. This proves interior placement.

\subsection{Boundary placement}

By the boundary theorem, at total zero every boundary realization is electrovacuum. Otherwise every realization satisfies
\begin{equation*}
 d\log W+\epsilon G=d\log A,\qquad D=W^2/A,\qquad -\Delta D=\mu\ge0 .
\end{equation*}
Here $D$ has end values $1/\sqrt{w_i}$. Hence
\begin{equation*}
 F=\tfrac\epsilon2(D\,dA-A\,dD),\qquad
             d\nu=\tfrac{\epsilon k}{2} A\mu\,dV_0 .
\end{equation*}
For compactly supported sources, $D$ is its harmonic interpolant plus $\mathcal G\mu$. Comparing $W=\sqrt{AD}$ with the harmonic pair at infinity gives
\begin{equation*}
          t_i=\tfrac k2\sqrt{w_i}\int h_i\mu\,dV_0=\int b_i\,d|\nu| .
\end{equation*}
Conversely any smooth compactly supported measure of sign $\epsilon$ with these moments prescribes $\mu$ by the preceding formula. The resulting pair gives exactly the required masses and charges by the same flux comparison, with equality in the scalar bound since one square slack vanishes.

It remains to describe the possible averages of $b$ on each $U_j$. Its image on \textbf{every} nonempty open set affinely spans the hyperplane. Indeed an affine identity multiplied by $A$ is a harmonic identity which continues to all of $M$ by unique continuation, and the end limits of $b$ are all unit coordinate vectors. Thus an average against a smooth probability density belongs to the relative interior. A supporting affine equality would hold on the open set of positive density. Here one may take the closed convex hull since taking closure preserves relative interior.

Conversely a point of the relative interior lies in the relative interior of a finite polytope with vertices from the image. To see this take a small simplex about the point inside the convex hull and express each vertex as a finite convex combination. Replacing the resulting image points by averages over sufficiently small smooth bumps preserves interior containment by the positive distance to supporting hyperplanes. A convex combination of these bumps therefore realizes the point. Applying this to each summand proves (10.1).

The dimension distinction is sharp even for the interior statement with the empty list. In dimension three choose the neutral pair above threshold in Theorems 7.1 and 7.3 and a sourced realization strictly below the divergence-free infimum. It must be interior by boundary rigidity at total zero, yet the empty prescription fails.

\section{Consequences and examples}

\subsection{Recovery of the conductances}

Suppose we know the infima for the sum of the mass increments over all charges. It suffices to know the large-charge behavior for neutral directions whose entries are all nonzero. Given a proper nonempty subset $S$ of the labeled ends, use the vector
\begin{equation*}
             v_i=\begin{cases}
                    1/|S|&i\in S,\\
                    -1/|S^c|&i\notin S.
                  \end{cases}
\end{equation*}
Then $\|v\|_1=2$. By (8.1) the cut conductance is
\begin{equation*}
   C(S)=\sum_{i\in S,\,j\notin S}c_{ij}
       =\lim_{t\to\infty}\frac{2t-I(tv)}4 .
\end{equation*}
Set $C(\varnothing)=C(\{1,\ldots,l\})=0$. Each edge is counted twice in the sum of the singleton cuts at its two vertices and disappears from the cut of their union. Edges incident to just one of the two cancel. Consequently
\begin{equation*}
          c_{ij}=\tfrac12\big(C(\{i\})+C(\{j\})-C(\{i,j\})\big).
\end{equation*}
Thus at most $l+\binom l2$ directions suffice. In dimensions at least four these data may be taken entirely in electrovacuum. In dimension three the conclusion uses the full admissible class.

The recovery admits a direct error estimate. Suppose for every selected direction the given values along a sequence $t_k\to\infty$ have absolute errors with limit superior at most $\delta$. Limiting upper or lower intercepts give cut estimates with errors at most $\delta/4$. The individual conductance errors are at most $3\delta/8$. This concerns absolute errors in the values. Errors of fixed relative size as $t$ grows need not preserve the constant term. No recovery of the interior metric from these finitely many numbers is asserted.

\subsection{Two ends and a third end}

Let $l=2$ and $c=c_{12}$. For charges $(t,-t)$ the difference of the labels is $z=\operatorname{arsinh}(t/(2c))$. By Theorem 2.1 the harmonic pair attains the infimum. In fact it minimizes for every positive weight vector. For nonzero $z$ the two vectors of exponentials in that theorem span the two-dimensional weight space. Thus the least increments simultaneously are
\begin{equation*}
         a_1=a_2=2c(\cosh z-1)=\sqrt{t^2+4c^2}-2c .
\end{equation*}
Letting one weight decrease to zero gives the componentwise assertion. It follows at once that
\begin{equation*}
            I(t,-t)=2\sqrt{t^2+4c^2}-4c.
\end{equation*}
For $t>0$ its second derivative is positive and its slope tends to two. At the level of a single coordinate the large-charge correction to $t-2c$ is $2c^2/t+O(t^{-3})$, consistent with Theorem 8.1.

Now consider a symmetric three-ended example. Use two points at mutual distance one in Euclidean space, with the conformal factor
\begin{equation*}
               \phi=1+|x-x_1|^{-p}+|x-x_2|^{-p}.
\end{equation*}
Use $\phi^{4/p}\delta$ as reference. The three harmonic measures are the three summands divided by $\phi$. At the Euclidean infinity the other two harmonic measures have leading coefficient one. At either puncture use inversion of radius one in that center. Again both other harmonic measures have leading coefficient one. Hence all three conductances equal one.

For opposite charges at the punctures and zero charge at the original infinity, the potential solution has labels $(z,-z,0)$ where
\begin{equation*}
                  t=2(\sinh(2z)+\sinh z).
\end{equation*}
For every $t>0$ there is a strict gain from allowing curl, even if the divergence must vanish, by the charge-preserving variation of Section 2.4. There is also a finite threshold $T$ above which an optimizer in the full class does not exist. In three dimensions and above threshold the infima therefore satisfy two strict inequalities
\begin{equation*}
        I(Q)< \inf_{\mathrm{electrovacuum\ at\ }Q}\sum a_i
                 < \sum_i a_i^{(z,-z,0)}.
\end{equation*}
In dimensions at least four the first sign becomes equality while the second remains strict. Thus failure of optimality of exact potentials is separate from the gap due to the divergence constraint.

\subsection{Concentration along every minimizing sequence}

In dimensions at least four take a neutral charge and positive weights with nonzero residual in Theorem 7.2. Let $(W_j,G_j)$ be any electrovacuum sequence approaching the full weighted infimum at that charge. Such a sequence exists by Theorem 9.1. Then for each end with nonzero residual and every fixed closed coordinate annulus there with nonempty interior,
\begin{equation*}
                         \|W_j\|_{L^4(\mathrm{annulus})}\longrightarrow\infty.
\end{equation*}
Indeed the proof in Section 7.3 up to its use of the two-dimensional sphere works with $p\omega/2$ replacing $2\pi$. It gives strong local convergence of $G_j$ and of $\log W_j$ in $L^2$ to the corresponding response fields. If $W_j$ had a bounded subsequence in $L^4$ on the annulus, $W_j^2$ would be bounded in $L^2$ and converge in measure, hence weakly in $L^2$ along that subsequence. Pair $W_j^2G_j$ with the differential of a smooth function equal to one near that infinity and zero at every other end, whose transition is contained in the annulus. The weak and strong convergences give the pairing for the response as limit. Since the fields are solenoidal, the pairings are the fixed flux at that end. This contradicts nonzero residual.

This explains why compactness for the auxiliary equations of Section 8 cannot be applied to the competitors of Section 9. In particular there is no sequence of uniformly bounded conformal factors on even a single such annulus that can exhibit the sharp infimum.

\subsection{The range of total source variation}

For an interior point of $\mathcal R$ in dimension at least four put $q=\sum Q_i$. Fix two disjoint small balls. For any $L>|q|$ choose the prescribed signed amounts
\begin{equation*}
                 c_1=(q+L)/2,\qquad c_2=(q-L)/2 .
\end{equation*}
Theorem 10.1 yields equality data with total variation $L$ of the normalized charge measure, supported in those balls. At $L=|q|$ use a single ball if $q\ne0$ and the empty list otherwise. By the triangle inequality these possibilities exhaust the full range of total variations, namely $[|q|,\infty)$. At a realized boundary point the range is instead the singleton $\{|q|\}$ by Section 5. The physical volume element in the definition of charge is essential here.

There is no contradiction with the nonnegative scalar cost. In reference variables that cost contributes $|\operatorname{div} F|/W$ to the right side of the scalar equation. Integration over the reference yields, in the equality case,
\begin{equation*}
 \sum_i a_i =
 k\int_M\left(W^{-3}|F|^2+W^{-1}|\operatorname{div}F|\right).
\end{equation*}
Consequently an equality solution with total variation $L$ satisfies $L\le(\sup_M W)\sum_i a_i$. At fixed interior data, forcing $L$ to be large requires correspondingly large conformal factors somewhere, even without taking any minimizing limit.


\begin{thebibliography}{99}
\bibitem{McC} S. McCormick, A conformal reduction for the $X$-ADM mass, \arx{2607.03629}.
\bibitem{BL} D. R. Brill and R. W. Lindquist, Interaction energy in geometrostatics, Phys. Rev. 131 (1963), 471--476.
\bibitem{SA} C. Sormani and I. Stavrov Allen, Geometrostatic manifolds of small ADM mass, \arx{1707.03008}.
\bibitem{Aronszajn} N. Aronszajn, A unique continuation theorem for solutions of elliptic partial differential equations or inequalities of second order, J. Math. Pures Appl. 36 (1957), 235--249.

\bibitem{ADM} R. Arnowitt, S. Deser and C. W. Misner, The dynamics of general relativity, in \emph{Gravitation: An Introduction to Current Research}, Wiley, 1962, 227--265. Reprinted as \arx{gr-qc/0405109}.
\bibitem{Bartnik} R. Bartnik, The mass of an asymptotically flat manifold, Comm. Pure Appl. Math. 39 (1986), 661--693.
\bibitem{LP} J. M. Lee and T. H. Parker, The Yamabe problem, Bull. Amer. Math. Soc. 17 (1987), 37--91.
\bibitem{McOwen} R. C. McOwen, The behavior of the Laplacian on weighted Sobolev spaces, Comm. Pure Appl. Math. 32 (1979), 783--795.
\bibitem{MO} C. Mantegazza and F. Oronzio, $X$-ADM mass and $X$-positive mass theorem, \arx{2602.11372}.
\bibitem{FF} S. Fraser and S. V. P. Funkhouser, Energy extremum principle for charged black holes, \arx{1509.03902}.
\bibitem{WY} G. Weinstein and S. Yamada, On a Penrose inequality with charge, \arx{math/0405602}.
\bibitem{KWY} M. A. Khuri, G. Weinstein and S. Yamada, On the Riemannian Penrose inequality with charge and the cosmic censorship conjecture, \arx{1306.0206}.
\bibitem{Matter} S. McCormick, On the charged Riemannian Penrose inequality with charged matter, \arx{1907.07967}.
\bibitem{ACP} A. Alaee, A. J. Cabrera Pacheco and C. Cederbaum, Asymptotically flat extensions with charge, \arx{1903.09014}.
\bibitem{Ganz} D. Ganz, Sharp charged Penrose inequalities with exterior sources, \href{https://hexagonmath.org/2701.01882v1}{Hexagon 2701.01882v1}.
\bibitem{CIP} P. T. Chru\'sciel, J. Isenberg and D. Pollack, Initial data engineering, \arx{gr-qc/0403066}.
\bibitem{IMP} J. Isenberg, D. Maxwell and D. Pollack, A gluing construction for non-vacuum solutions of the Einstein constraint equations, \arx{gr-qc/0501083}.
\bibitem{FM} I. Fonseca and S. M\"uller, $\mathcal A$-quasiconvexity, lower semicontinuity, and Young measures, SIAM J. Math. Anal. 30 (1999), 1355--1390.
\bibitem{Moser} J. Moser, A sharp form of an inequality by N. Trudinger, Indiana Univ. Math. J. 20 (1971), 1077--1092.
\bibitem{Onofri} E. Onofri, On the positivity of the effective action in a theory of random surfaces, Comm. Math. Phys. 86 (1982), 321--326.
\bibitem{GT} D. Gilbarg and N. S. Trudinger, \emph{Elliptic Partial Differential Equations of Second Order}, Classics in Mathematics, Springer, 2001.
\bibitem{GW} M. Gr\"uter and K.-O. Widman, The Green function for uniformly elliptic equations, Manuscripta Math. 37 (1982), 303--342.
\bibitem{Rock} R. T. Rockafellar, \emph{Convex Analysis}, Princeton University Press, 1970.
\bibitem{KP} S. G. Krantz and H. R. Parks, \emph{The Implicit Function Theorem: History, Theory, and Applications}, Birkh\"auser, 2002.
\bibitem{Evans} L. C. Evans, \emph{Partial Differential Equations}, second edition, Graduate Studies in Mathematics 19, American Mathematical Society, 2010.
\end{thebibliography}
\end{document}